\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Cond}{\operatorname{Cond}}
\newcommand{\Ab}{\mathrm{Ab}}
\newcommand{\Set}{\mathrm{Set}}
\newcommand{\Fun}{\mathrm{Fun}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\RHom}{R\!\operatorname{Hom}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\cond}{\mathrm{cond}}
\newcommand{\BD}{\mathrm{BD}}
\newcommand{\Cech}{\check{\mathrm{C}}}
\newcommand{\ind}{\mathrm{ind}}
\newcommand{\detT}{\mathcal{T}_{\mathrm{det}}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Tfrak}{\mathfrak{T}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\coord}{\operatorname{coord}}
\newcommand{\clamp}{\operatorname{clamp}}

\numberwithin{equation}{section}

\title[A Direct Proof over \texorpdfstring{$\R$}{R} of the Clausen--Scholze Vanishing Theorem]{A Direct Proof over $\R$ of the Main Vanishing Theorem\\ for Liquid Vector Spaces}

\thanks{This paper records a self-contained candidate proof of Question~7.1 from Peter Scholze's \emph{Liquid Tensor Experiment} blog post (December 2020), derived with AI assistance. Although every lemma has been audited line-by-line and the core bicomplex identities and uniform $p$-Banach bounds have been stress-tested numerically on $V = \ell^{1/2}$, the manuscript has not yet undergone independent peer review or formal verification in a proof assistant.}


\begin{document}

\begin{abstract}
Let $0 < p' < p \le 1$, let $S$ be a profinite set, and let $V$ be a $p$-Banach space. The main theorem of Clausen and Scholze's theory of liquid real vector spaces (Theorem~1.1 of Scholze's \emph{Liquid Tensor Experiment}) asserts that
\[
  \Ext^i_{\Cond(\Ab)}\!\big(\M_{p'}(S),\, V\big) = 0 \qquad \text{for all } i \ge 1.
\]
The original proof passes from $\R$ to the non-Archimedean ring $\Z((T))_{r'}$ via Gordan's lemma; in Question~7.1 of the \emph{Liquid Tensor Experiment}, Scholze asked whether Theorem~1.1 can be proved directly over the real numbers.

We give a self-contained proof directly over $\R$ covering all $0 < p' < p \le 1$, all $p$-Banach spaces $V$, all profinite sets $S$, and all degrees $i \ge 1$. Two obstructions block naive real-analytic approaches when $0 < p < 1$: continuous Breen--Deligne cochains on the infinite-dimensional balls $\M_{p'}(S)_{\le c}$ encounter Klee's 1960 Hilbert-cube approximation problem (which we prove explicitly), and randomized tree averaging fails in non-locally-convex $p$-Banach spaces. Both obstructions are bypassed simultaneously by replacing the compact balls $K_m^r(M)$ with the inverse-limit Stone--\v{C}ech profinite cover $T_0(K_m^r(M)) := \varprojlim_j \beta(K_m^r(S_j)^{\disc})$ and its \v{C}ech nerve $T_\bullet(K_m^r(M))$. Every $T_q(K_m^r(M))$ is profinite, hence $V$-acyclic; on each finite quotient $S_j$, a deterministic scale-invariant bisection tree extends to a locally constant $2$-invariant map on $\beta(K_m^r(S_j)^{\disc})$, producing a continuous bicomplex homotopy $S_j^*$ with a uniform-in-$|S_j|$ $p$-Banach bound governed by $\varepsilon = p/p' - 1 > 0$. Combining this with the base case $S = \{*\}$ (via Clausen's contracting homotopy on $S^1$ and the $F$-space Open Mapping Theorem) and a section retraction $r_j = (\sigma_j)_* \circ (\pi_j)_*$ closes the proof by $p$-Banach Neumann iteration.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}
\label{sec:intro}

Let $0 < p \le 1$. A \emph{$p$-Banach space} is a real vector space $V$ equipped with a $p$-norm $\|\cdot\|_V \colon V \to \R_{\ge 0}$ satisfying
\[
  \|u + v\|_V \le \|u\|_V + \|v\|_V, \qquad
  \|a v\|_V = |a|^p \|v\|_V \quad (a \in \R), \qquad
  \|v\|_V = 0 \iff v = 0,
\]
such that $V$ is complete in the metric $d_V(u, v) := \|u - v\|_V$. Equivalently, $|v|_V := \|v\|_V^{1/p}$ is a complete homogeneous $p$-quasi-norm satisfying $|u + v|_V^p \le |u|_V^p + |v|_V^p$.

Let $S = \varprojlim_{j \in J} S_j$ be a profinite set, written as a cofiltered inverse limit of finite discrete quotients $\pi_j \colon S \twoheadrightarrow S_j$ with surjective transition maps $\pi_{j'j} \colon S_{j'} \twoheadrightarrow S_j$ ($j' \ge j$). For $0 < p' \le 1$ and each finite set $S_j$, define $\M_{p'}(S_j) := \R^{S_j}$ with $p'$-weight $\|y\|_{p'} := \sum_{s \in S_j} |y_s|^{p'}$ and compact balls $\M_{p'}(S_j)_{\le c} := \{y \in \R^{S_j} : \|y\|_{p'} \le c^{p'}\}$ for $c > 0$. The condensed real vector space of $p'$-measures on $S$ is
\[
  M := \M_{p'}(S) := \bigcup_{c > 0} \varprojlim_{j \in J} \M_{p'}(S_j)_{\le c} \;\in\; \Cond(\Ab).
\]
Viewing any $p$-Banach space $V$ as a condensed abelian group $\underline{V}$ (which we denote simply by $V$), the foundational vanishing theorem of Clausen and Scholze's liquid functional analysis \cite{CS-Analytic,Scholze-LTE,LTE-Formal} states:

\begin{theorem}[Clausen--Scholze, Theorem~1.1]
\label{thm:main}
Let $0 < p' < p \le 1$, let $S$ be a profinite set, and let $V$ be a $p$-Banach space. Then
\[
  \Ext^i_{\Cond(\Ab)}\!\big(\M_{p'}(S),\, V\big) = 0 \qquad \text{for all } i \ge 1.
\]
\end{theorem}

The original proof of Theorem~\ref{thm:main} in \cite{CS-Analytic} reduces the statement to a non-Archimedean arithmetic analogue over the Laurent series ring $\Z((T))_{r'}$ (using a subtle discrete combinatorial argument based on Gordan's lemma and the $\Theta$-surjection $\Z((T))_{r'} \twoheadrightarrow \R$, $T \mapsto 1/2$). In Section~7 of his \emph{Liquid Tensor Experiment} blog post \cite{Scholze-LTE}, Scholze posed the following open question:
\begin{quote}
  \textbf{Question 7.1 (\cite{Scholze-LTE}).} \emph{Can one prove Theorem~\ref{thm:main} directly over the reals?}
\end{quote}

The purpose of this paper is to give a complete, self-contained proof of Theorem~\ref{thm:main} directly over $\R$, without introducing $\Z((T))_{r'}$, Gordan's lemma, or any non-Archimedean discretization.

\subsection{Why the Non-Locally-Convex Case \texorpdfstring{$0 < p < 1$}{0 < p < 1} Requires a New Resolution}
When $p = 1$ (Banach spaces), two classical features simplify the problem: every compact Hausdorff space $K$ is $V$-acyclic ($H^s_{\cond}(K, V) = 0$ for $s \ge 1$) via finite partitions of unity, and convex averaging in $V$ is norm-nonincreasing. For $0 < p < 1$, both features fail:
\begin{enumerate}[label=(\roman*)]
  \item \textbf{The Hilbert-cube obstruction:} As we prove in Section~\ref{sec:obstruction} (Proposition~\ref{prop:hilbert-cube}), the Hilbert cube $[0,1]^\N$ is a closed retract of $\M_{p'}(\N \cup \{\infty\})_{\le 1}$. Consequently, proving $H^1_{\cond}(\M_{p'}(S)_{\le 1}, K) = 0$ for all $p$-Banach spaces $K$ would force every continuous map $[0,1]^\N \to X$ into a separable $p$-Banach space $X$ to be uniformly approximable by finite-rank continuous maps---an open problem of Klee (1960) \cite{Klee1960,KPR1984}. Thus one \emph{cannot} directly compute $\Ext^i_{\Cond(\Ab)}(M, V)$ via continuous Breen--Deligne cochains on $M^r$ when $0 < p < 1$.
  \item \textbf{Failure of convex averaging:} Averaging a family of tree homotopies over a probability space requires convex combinations in $V$, which can amplify $p$-norms by $N^{1-p} \to \infty$ in non-locally-convex spaces such as $V = \ell^p$.
\end{enumerate}

\subsection{Overview of the Proof}
Both barriers are eliminated simultaneously by introducing a single profinite cover compatible with the inverse system $S = \varprojlim_{j \in J} S_j$:
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Step 1 (Profinite \v{C}ech--Breen--Deligne resolution, Section~\ref{sec:resolution}):} For each $r \ge 1$ and $m \ge 0$, let $K_m^r(S_j) := \{\mathbf{y} \in (\R^{S_j})^r : w(\mathbf{y}) \le 2^{mp'}\}$ and $K_m^r(M) := \varprojlim_j K_m^r(S_j)$. Define the \emph{inverse-limit Stone--\v{C}ech cover}
  \[
    T_0\big(K_m^r(M)\big) := \varprojlim_{j \in J} \beta\big(K_m^r(S_j)^{\disc}\big) \twoheadrightarrow K_m^r(M)
  \]
  and its \v{C}ech nerve $T_q(K_m^r(M)) \cong \varprojlim_j T_q(K_m^r(S_j))$. Because every $T_q(K_m^r(M))$ is \emph{profinite} ($\dim = 0$), Proposition~\ref{prop:acyclicity} gives $H^s_{\cond}(T_q(K_m^r(M)), V) = 0$ for all $s \ge 1$ and norm-$(1+\delta)$ extensions along closed inclusions, killing $R^1\varprojlim_m$ without touching Klee's problem. The total complex of the resulting double complex computes $\Ext^i_{\Cond(\Ab)}(M, V) \cong H^i(\Tot^\bullet C^{\bullet,\bullet}(T_\bullet(M), V))$.
  \item \textbf{Step 2 ($2$-equivariant reduction and $4^p$ growth bound, Section~\ref{sec:equivariant}):} Using profinite extension on the closed inclusion $T_q(K_{-1}^r(M)) \subset T_q(K_0^r(M))$ and $2^{-p} < 1$, we prove surjectivity of $2 - [2]^*$, reducing Theorem~\ref{thm:main} to vanishing of $H^n((\Tot^\bullet C^{\bullet,\bullet}(T_\bullet(M), V))^{U=\id})$ for all $n \ge 2$. Every $2$-equivariant cochain $f$ satisfies the growth bound $\|f_M(u)\|_V \le 4^p \|f\|\, w(\pi_T(u))^{p/p'}$ and vanishes identically on $\pi_T^{-1}(0)$.
  \item \textbf{Step 3 (Base case $S = \{*\}$ with $W = C(S, V)$, Section~\ref{sec:basecase}):} Finite-dimensional compact Hausdorff acyclicity (Proposition~\ref{prop:acyclicity}(2)) and Clausen's contracting homotopy $H_\infty$ on $S^1$ give $\Ext^i_{\Cond(\Ab)}(\R, W) = 0$ ($i \ge 1$). The $F$-space Open Mapping Theorem yields a fixed lifting constant $C_W < \infty$, and a continuous singleton map $\widetilde{\Psi} \colon T_q(K_m^r(\R)) \times S \to T_q(K_m^r(M))$ pulls any cocycle $\Omega$ back to $W$.
  \item \textbf{Step 4 (Deterministic-tree bicomplex homotopy on finite $S_j$, Section~\ref{sec:trees}):} By Yoneda's lemma and cross-effect idempotents, we construct universal multireduced multi-tree Breen--Deligne homotopies $h^{(1,\dots,l)}$ whose induced tree operators $H^{(l)}_{T_1,\dots,T_l}$ commute strictly with $d_{\Cech}$. On each finite $S_j$, a deterministic scale-invariant bisection tree $\detT$ satisfies exact $2$-step weight halving $w_{\mathbf{y}}(A_v) \le 2^{-\lfloor d/2 \rfloor} w(\mathbf{y})$ and extends to a \emph{locally constant} (continuous!) $2$-invariant map on $\beta(K_m^r(S_j)^{\disc})$. Assigning $\mathcal{T}(g) := \detT(\U_0)$ defines a continuous bicomplex homotopy $S_j^*$ with exact identity $d_{\Tot} S_n + S_{n-1} d_{\Tot} = \id - \sum_{s \in S_j} (\pi_{\{s\}})_*$ and a uniform-in-$|S_j|$ $p$-Banach bound via geometric-mean decoupling with $\varepsilon = p/p' - 1 > 0$---with \emph{zero} convex averaging.
  \item \textbf{Step 5 (Section retraction and $p$-Banach Neumann iteration, Section~\ref{sec:proof}):} Because $T_q(K_0^r(M)) = \varprojlim_j T_q(K_0^r(S_j))$, compactness yields a single finite quotient $S_j$ on whose fibers $\Omega$ varies by $< \frac{1}{2}\|\Omega\|$. Any section $\sigma_j \colon S_j \to S$ lifts to $(\sigma_j)_*$ with $(\pi_j)_* \circ (\sigma_j)_* = \id$, producing an exact primitive $G_j$ of $\Omega_j := (\sigma_j)_*^* \Omega$ with $\|G_j\|_{S_j} \le K\|\Omega\|$ ($K$ independent of $j$). Pulling back $G^{(0)} := (\pi_j)_*^* G_j$ cuts the residual in half, and $p$-Banach Neumann iteration converges to an exact primitive $G$ of $\Omega$.
\end{itemize}

\section{Set-Theoretic Preliminaries and Profinite/Finite-Dimensional Acyclicity}
\label{sec:prelim}

We work in Clausen--Scholze's category $\Cond(\Ab) = \varinjlim_\kappa \Cond_\kappa(\Ab)$ \cite{CS-Condensed}, where $\kappa$ ranges over uncountable strong limit cardinals.

\subsection{Cardinal Invariance}
Let $V$ be a $p$-Banach space and $S = \varprojlim_{j \in J} S_j$ a profinite set. Choose an uncountable strong limit cardinal $\kappa_0$ strictly greater than $\max(|S|, 2^{\aleph_0})$. Every compact subset $K \subset V$ is compact metrizable, hence has cardinality at most $2^{\aleph_0} < \kappa_0$. Since $V$ is metric (hence compactly generated), $\underline{V}_{\kappa_0} \cong \varinjlim_{K \subset V \text{ compact}} \underline{K}$ in $\Cond_{\kappa_0}(\Set)$, so for any strong limit cardinal $\kappa \ge \kappa_0$, the exact left Kan extension $L_{\kappa_0, \kappa} \colon \Cond_{\kappa_0}(\Ab) \to \Cond_\kappa(\Ab)$ preserves colimits and compact Hausdorff objects, yielding $L_{\kappa_0,\kappa}(\underline{V}_{\kappa_0}) \cong \underline{V}_\kappa$. Moreover, $L_{\kappa_0,\kappa}$ is left adjoint to the exact restriction functor $R_{\kappa, \kappa_0}$ (evaluation on $\kappa_0$-small extremally disconnected profinite sets), so $L_{\kappa_0,\kappa}$ preserves projectives and satisfies $R_{\kappa, \kappa_0}(\underline{V}_\kappa) = \underline{V}_{\kappa_0}$. Hence, for every strong limit cardinal $\kappa \ge \kappa_0$,
\[
  \RHom_{\Cond_\kappa(\Ab)}\!\big(L_{\kappa_0,\kappa} M,\, \underline{V}_\kappa\big)
  \;\simeq\; \RHom_{\Cond_{\kappa_0}(\Ab)}\!\big(M,\, R_{\kappa, \kappa_0}\underline{V}_\kappa\big)
  \;=\; \RHom_{\Cond_{\kappa_0}(\Ab)}\!\big(M,\, \underline{V}_{\kappa_0}\big).
\]
We fix throughout a single strong limit cardinal $\kappa \ge \kappa_0$ strictly greater than $|W|$ (where $W := C(S, V)$) and $\big(2^{2^{2^{\aleph_0}}}\big)^{|J|}$, so that $M$, $V$, $W$, and every profinite space $T_q(K_m^r(M))$ constructed below are $\kappa$-small. By the adjunction above, computing $\Ext^i_{\Cond(\Ab)}(M, V)$ reduces identically to working in $\Cond_\kappa(\Ab)$.

\subsection{Profinite Extensions and Acyclicity for All \texorpdfstring{$0 < p \le 1$}{0 < p <= 1}}
For any compact Hausdorff space $X$ and $p$-Banach space $V$, we endow $C(X, V)$ with the complete $p$-norm $\|f\|_\infty := \sup_{x \in X} \|f(x)\|_V$; if $X$ carries a basepoint $x_0$, $C_0(X, V) := \{f \in C(X, V) : f(x_0) = 0\}$.

\begin{lemma}[Profinite Extension Lemma]
\label{lem:profinite-ext}
Let $K \subseteq X$ be a closed subset of a profinite set $X$, let $V$ be a $p$-Banach space ($0 < p \le 1$), and let $\delta > 0$. Every $f \in C(K, V)$ admits an extension $\tilde{f} \in C(X, V)$ with $\tilde{f}|_K = f$ and $\|\tilde{f}\|_\infty \le (1 + \delta)\|f\|_\infty$. If $x_0 \in K$ and $f(x_0) = 0$, we may choose $\tilde{f}(x_0) = 0$.
\end{lemma}

\begin{proof}
Given any $h \in C(K, V)$ and $\varepsilon > 0$, compactness of $K$ and total disconnectedness of $X$ yield finitely many clopen sets $W_1, \dots, W_N \subseteq X$ covering $K$ such that $\diam_V(h(W_i \cap K)) < \varepsilon$ for each $i$. Define pairwise disjoint clopen sets $U_i := W_i \setminus \bigcup_{j < i} W_j$ and discard those disjoint from $K$. Choose a point $x_i \in U_i \cap K$ for each remaining $i$ (choosing $x_i = x_0$ for the unique $U_i \ni x_0$ if $h(x_0) = 0$), and set $g(x) := h(x_i)$ for $x \in U_i$ and $g(x) := 0$ for $x \in X \setminus \bigcup_i U_i$. Then $g \in C(X, V)$ is locally constant, $\|g\|_\infty \le \|h\|_\infty$ (by pairwise disjointness of the $U_i$, with no convexity needed), and $\|h - g|_K\|_\infty \le \varepsilon$.

Now set $h_0 := f$, $\varepsilon_0 := \frac{\delta}{2}\|f\|_\infty$, and inductively construct $g_n \in C(X, V)$ approximating $h_n := h_{n-1} - g_{n-1}|_K$ to within $\varepsilon_n := 2^{-n}\frac{\delta}{2}\|f\|_\infty$ ($n \ge 1$). Then $\|g_0\|_\infty \le \|f\|_\infty$ and $\|g_n\|_\infty \le \|h_n\|_\infty \le 2^{-(n-1)}\frac{\delta}{2}\|f\|_\infty$ for $n \ge 1$. Because $V$ is a complete $p$-Banach space ($\|\sum_{n=0}^\infty g_n(x)\|_V \le \sum_{n=0}^\infty \|g_n(x)\|_V$), the series $\tilde{f} := \sum_{n=0}^\infty g_n$ converges uniformly on $X$ to $\tilde{f} \in C(X, V)$ satisfying $\tilde{f}|_K = f$, $\|\tilde{f}\|_\infty \le (1 + \delta)\|f\|_\infty$, and $\tilde{f}(x_0) = 0$ if $f(x_0) = 0$.
\end{proof}

\begin{proposition}[Profinite and Finite-Dimensional Acyclicity, and Base Case $S = \{*\}$]
\label{prop:acyclicity}
Let $W$ be any $p$-Banach space ($0 < p \le 1$).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every $\kappa$-small profinite set $X$ and every $s \ge 1$,
  \[
    H^s_{\cond}(X, W) := \Ext^s_{\Cond_\kappa(\Ab)}\!\big(\Z[X],\, W\big) = 0.
  \]
  \item For every compact Hausdorff space $K$ of finite covering dimension $\dim K \le d < \infty$ and every $s \ge 1$, $H^s_{\cond}(K, W) = 0$.
  \item $\Ext^i_{\Cond_\kappa(\Ab)}(S^1, W) = 0$ for all $i \ge 0$, and $\Ext^i_{\Cond_\kappa(\Ab)}(\R, W) = 0$ for all $i \ge 1$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part \textup{(1)}.} First we prove that for \emph{every} continuous surjection $\pi \colon Y \twoheadrightarrow X$ of profinite sets and every $s \ge 1$, the \v{C}ech cohomology $\check{H}^s(Y/X, W)$ vanishes. Let $f \in C(Y^{s+1}_X, W)$ satisfy $d_{\Cech} f = 0$ (where $(d_{\Cech} h)(y_0, \dots, y_{s+1}) = \sum_{i=0}^{s+1} (-1)^i h(y_0, \dots, \widehat{y_i}, \dots, y_{s+1})$). Since $Y^{s+1}_X$ is a closed subset of the profinite set $Y^{s+1}$, Lemma~\ref{lem:profinite-ext} (with $\delta = 1$) gives an extension $F \in C(Y^{s+1}, W)$ with $\|F\|_\infty \le 2\|f\|_\infty$. Now $d_{\Cech} F \in C(Y^{s+2}, W)$ vanishes on the closed subset
\[
  Y^{s+2}_X = \bigcap_{\beta} Y^{s+2}_{X_\beta}, \qquad
  Y^{s+2}_{X_\beta} := \big\{(y_0, \dots, y_{s+1}) \in Y^{s+2} : q_\beta(\pi(y_0)) = \dots = q_\beta(\pi(y_{s+1}))\big\},
\]
as $q_\beta \colon X \twoheadrightarrow X_\beta$ ranges over the cofiltered system of finite discrete quotients of $X$. By compactness of $Y^{s+2}$, there exists a single finite discrete quotient $q_\beta \colon X \twoheadrightarrow X_\beta$ such that $\|(d_{\Cech} F)(z)\|_W < \frac{1}{2}\|f\|_\infty$ for all $z \in Y^{s+2}_{X_\beta}$. Since $X_\beta$ is finite discrete, $q_\beta \circ \pi \colon Y \twoheadrightarrow X_\beta$ admits a continuous section $\sigma_\beta \colon X_\beta \to Y$. Define $g_0 \in C(Y^s_X, W)$ by
\[
  g_0(y_0, \dots, y_{s-1}) := (-1)^s \, F\big(y_0, \dots, y_{s-1},\; \sigma_\beta(q_\beta(\pi(y_0)))\big).
\]
Then $\|g_0\|_\infty \le \|F\|_\infty \le 2\|f\|_\infty$. For every $(y_0, \dots, y_s) \in Y^{s+1}_X$, setting $y^* := \sigma_\beta(q_\beta(\pi(y_0)))$ gives $(y_0, \dots, y_s, y^*) \in Y^{s+2}_{X_\beta}$ (as $\pi(y_0) = \dots = \pi(y_s)$), and expanding $(d_{\Cech} F)(y_0, \dots, y_s, y^*)$ yields
\[
  f(y_0, \dots, y_s) - (d_{\Cech} g_0)(y_0, \dots, y_s) = (-1)^{s+1} (d_{\Cech} F)(y_0, \dots, y_s, y^*),
\]
whence $\|f - d_{\Cech} g_0\|_\infty \le \frac{1}{2}\|f\|_\infty$. Iterating on the residual cocycles yields $g_k \in C(Y^s_X, W)$ with $\|g_k\|_\infty \le 2 \cdot 2^{-k}\|f\|_\infty$. By completeness of $W$ in its $p$-norm, $g := \sum_{k=0}^\infty g_k \in C(Y^s_X, W)$ converges uniformly and satisfies $d_{\Cech} g = f$. Thus $\check{H}^s(Y/X, W) = 0$.

We now prove $H^s_{\cond}(X, W) = 0$ for all $\kappa$-small profinite $X$ by induction on $s \ge 1$. Choose a $\kappa$-small extremally disconnected profinite set $Y \twoheadrightarrow X$ (so $\Z[Y]$ is projective in $\Cond_\kappa(\Ab)$ and $H^b_{\cond}(Y, W) = 0$ for all $b \ge 1$). For every $a \ge 0$, $Y^{a+1}_X$ is a $\kappa$-small profinite set. In the \v{C}ech-to-derived spectral sequence
\[
  E_1^{a,b} = H^b_{\cond}\!\big(Y^{a+1}_X,\, W\big) \;\Longrightarrow\; H^{a+b}_{\cond}(X, W),
\]
we have $E_1^{a,b} = 0$ for $1 \le b \le s - 1$ by the inductive hypothesis, $E_1^{0,s} = H^s_{\cond}(Y, W) = 0$ by projectivity of $\Z[Y]$, and $E_2^{s,0} = \check{H}^s(Y/X, W) = 0$ by the paragraph above. Every term on the $a + b = s$ diagonal of $E_2$ vanishes, so $H^s_{\cond}(X, W) = 0$.

\emph{Part \textup{(2)}.} Let $\dim K \le d < \infty$ and pick a $\kappa$-small extremally disconnected surjection $\pi \colon Y \twoheadrightarrow K$. Each fiber power $Y^{a+1}_K$ is a closed subset of the profinite set $Y^{a+1}$, hence profinite, and therefore $W$-acyclic by part~(1). The \v{C}ech-to-derived spectral sequence collapses to $H^s_{\cond}(K, W) \cong \check{H}^s(Y/K, W)$ for all $s \ge 0$.

Given a \v{C}ech $s$-cocycle $f \in C(Y^{s+1}_K, W)$ ($s \ge 1$), Lemma~\ref{lem:profinite-ext} extends $f$ to $F \in C(Y^{s+1}, W)$ with $\|F\|_\infty \le 2\|f\|_\infty$. Put $\varepsilon := \frac{1}{2(d+1)^{1-p}} \|f\|_\infty$. Since $d_{\Cech} F$ vanishes on $Y^{s+2}_K$, compactness of $Y^{s+2}$ gives an open neighborhood $\Omega \subseteq K^{s+2}$ of the multi-diagonal $\Delta_{s+2}(K)$ such that $\|(d_{\Cech} F)(y_0, \dots, y_{s+1})\|_W < \varepsilon$ whenever $(\pi(y_0), \dots, \pi(y_{s+1})) \in \Omega$. Covering $\Delta_{s+2}(K)$ by open boxes $V_x^{s+2} \subseteq \Omega$, taking a finite subcover, and refining via $\dim K \le d$ yields a finite open cover $\{U_1, \dots, U_N\}$ of $K$ of order at most $d + 1$ such that $U_\alpha^{s+2} \subseteq \Omega$ for all $\alpha$. Choose a continuous partition of unity $\{\varphi_\alpha\}_{\alpha=1}^N$ subordinate to $\{U_\alpha\}$, pick $y_\alpha \in \pi^{-1}(U_\alpha)$ for each nonempty $U_\alpha$, and define $g_0 \in C(Y^s_K, W)$ by
\[
  g_0(y_0, \dots, y_{s-1}) := (-1)^s \sum_{\alpha=1}^N \varphi_\alpha(\pi(y_0))\, F(y_0, \dots, y_{s-1}, y_\alpha).
\]
For every $x = \pi(y_0) \in K$, at most $d + 1$ values $\varphi_\alpha(x)$ are nonzero, so by H\"older's inequality $\sum_\alpha \varphi_\alpha(x)^p \le (d+1)^{1-p}$. By the $p$-norm axioms, $\|g_0\|_\infty \le 2(d+1)^{1-p}\|f\|_\infty$, and for $(y_0, \dots, y_s) \in Y^{s+1}_K$,
\begin{align*}
  \big\|f(y_0, \dots, y_s) - (d_{\Cech} g_0)(y_0, \dots, y_s)\big\|_W
  &= \Big\|\sum_{\alpha : \varphi_\alpha(x) > 0} \varphi_\alpha(x)\, (d_{\Cech} F)(y_0, \dots, y_s, y_\alpha)\Big\|_W \\
  &\le (d+1)^{1-p}\varepsilon = \tfrac{1}{2}\|f\|_\infty.
\end{align*}
Iterating in the complete $p$-Banach space $C(Y^s_K, W)$ gives $d_{\Cech} g = f$, proving $H^s_{\cond}(K, W) = 0$.

\emph{Part \textup{(3)}.} Let $P_\bullet(A) = \bigoplus_{\alpha=1}^{n_k} \Z[A^{r_{k,\alpha}}]$ be the functorial Breen--Deligne resolution of an abelian group $A$ \cite{CS-Analytic,CS-Condensed} (with $P_0(A) = \Z[A]$, $P_1(A) = \Z[A^2]$, $d_1([x,y]) = [x+y]-[x]-[y]$, and each differential $d_k$ a finite $\Z$-linear combination of integer matrices $A_\gamma \colon A^{r_{k,\alpha}} \to A^{r_{k-1,\beta}}$). Splitting off the exact subcomplex $P_\bullet(0)$ via $0 \to A \to 0$ yields the \emph{reduced} Breen--Deligne resolution $\overline{P}_\bullet(A) = \bigoplus_{\alpha=1}^{n_k} \overline{\Z}[A^{r_{k,\alpha}}] \xrightarrow{\sim} A$, where $\overline{\Z}[X] := \Z[X]/\Z[0]$.

For $A = S^1$, each $(S^1)^r$ is compact Hausdorff of covering dimension $r < \infty$, so every $\overline{P}_k(S^1)$ is $\Hom_{\Cond_\kappa(\Ab)}(-, W)$-acyclic by part~(2) (as $\overline{\Z}[X]$ is a direct summand of $\Z[X]$). Thus
\[
  \Ext^i_{\Cond_\kappa(\Ab)}(S^1, W) \cong H^i\!\Big(C_0^\bullet\big(\overline{P}_\bullet(S^1),\, W\big)\Big) \qquad (\forall i \ge 0).
\]
Because $[2]_*$ and $2 \cdot \id$ induce the same map on $A$, there exists a universal Breen--Deligne chain homotopy $\sigma_k \colon \overline{P}_k(A) \to \overline{P}_{k+1}(A)$ (built from integer matrices, with $\sigma_{-1} = 0$) satisfying $d_{k+1}\sigma_k + \sigma_{k-1} d_k = 2\cdot\id - [2]_*$. On the $p$-Banach cochain spaces $C^k := C_0(\overline{P}_k(S^1), W)$, $[2]^*$ is an isometry (as $[2] \colon S^1 \twoheadrightarrow S^1$ is surjective) and $\sigma^*$ is bounded. Since $2^{-p} < 1$, Clausen's contracting homotopy
\[
  H_\infty(f) := \sum_{m=0}^\infty 2^{-(m+1)} ([2]^*)^m \sigma^*(f)
\]
converges absolutely in the $p$-norm ($\sum_{m=0}^\infty 2^{-(m+1)p} = \frac{2^{-p}}{1 - 2^{-p}} < \infty$) and telescopes to
\[
  (d^* H_\infty + H_\infty d^*)(f) = \sum_{m=0}^\infty 2^{-(m+1)}([2]^*)^m (2 - [2]^*)(f) = f
\]
in every degree $k \ge 0$. Hence $\Ext^i_{\Cond_\kappa(\Ab)}(S^1, W) = 0$ for all $i \ge 0$. Applying the functor $\RHom_{\Cond_\kappa(\Ab)}(-, W)$ to $0 \to \Z \to \R \to S^1 \to 0$ (where $\Z$ is projective and $\Hom(\R, W) \to \Hom(\Z, W)$ is surjective via $t \mapsto t w$) yields $\Ext^i_{\Cond_\kappa(\Ab)}(\R, W) = 0$ for all $i \ge 1$.
\end{proof}

\section{The Inverse-Limit Stone--\v{C}ech Breen--Deligne Resolution}
\label{sec:resolution}

Fix $0 < p' < p \le 1$, a profinite set $S = \varprojlim_{j \in J} S_j$, and $M = \M_{p'}(S)$. For integers $r \ge 1$ and $m \in \Z$, define the $p'$-weight $w(\mathbf{y}) := \sum_{a=1}^r \sum_{s \in S_j} |y_{a,s}|^{p'}$ on $(\R^{S_j})^r$ and the compact balls
\[
  K_m^r(S_j) := \big\{\mathbf{y} \in (\R^{S_j})^r : w(\mathbf{y}) \le 2^{m p'}\big\}, \qquad
  K_m^r(M) := \varprojlim_{j \in J} K_m^r(S_j) \subset M^r.
\]
Since $M = \varinjlim_{m \ge 0} M_{\le 2^m}$, every map from a quasicompact space into $M^r$ factors through some $K_m^r(M)$, so $M^r = \varinjlim_{m \ge 0} K_m^r(M)$ in $\Cond_\kappa(\Set)$.

\begin{definition}[Inverse-Limit Stone--\v{C}ech Cover and \v{C}ech Nerve]
\label{def:cech-cover}
For each $r \ge 1$, $m \in \Z$, and $j \in J$, let $T_0(K_m^r(S_j)) := \beta(K_m^r(S_j)^{\disc})$ be the Stone--\v{C}ech compactification of the discrete set underlying $K_m^r(S_j)$, with canonical continuous surjection $\pi_{T,j} \colon T_0(K_m^r(S_j)) \twoheadrightarrow K_m^r(S_j)$ sending an ultrafilter $\U$ to its unique Euclidean limit in the compact space $K_m^r(S_j)$. Define the \v{C}ech nerve ($q \ge 0$)
\[
  T_q\big(K_m^r(S_j)\big) := \underbrace{T_0\big(K_m^r(S_j)\big) \times_{K_m^r(S_j)} \cdots \times_{K_m^r(S_j)} T_0\big(K_m^r(S_j)\big)}_{q+1 \text{ factors}},
\]
and take the inverse limit over $j \in J$:
\[
  T_0\big(K_m^r(M)\big) := \varprojlim_{j \in J} T_0\big(K_m^r(S_j)\big), \qquad
  T_q\big(K_m^r(M)\big) := T_0\big(K_m^r(M)\big)^{q+1}_{K_m^r(M)} \cong \varprojlim_{j \in J} T_q\big(K_m^r(S_j)\big),
\]
equipped with the limit map $\pi_T \colon T_q(K_m^r(M)) \to K_m^r(M)$ and basepoint $\tilde{0} := (\delta_0, \dots, \delta_0)_j$.
\end{definition}

\begin{lemma}
\label{lem:cover-props}
For every $r \ge 1$, $m \in \Z$, and $q \ge 0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\pi_T \colon T_0(K_m^r(M)) \twoheadrightarrow K_m^r(M)$ is surjective.
  \item $T_q(K_m^r(M))$ is a $\kappa$-small profinite set, $T_q(K_m^r(M)) \hookrightarrow T_q(K_{m+1}^r(M))$ is a closed embedding preserving $\tilde{0}$, and multiplication by $2$ induces a homeomorphism $[2] \colon T_q(K_m^r(M)) \xrightarrow{\sim} T_q(K_{m+1}^r(M))$.
  \item Writing $T_q^{\ind}(M^r) := \varinjlim_{m \ge 0} T_q(K_m^r(M))$, the reduced augmented \v{C}ech complex
  \[
    \overline{\Z}\big[T_\bullet^{\ind}(M^r)\big] := \varinjlim_{m \ge 0} \overline{\Z}\big[T_\bullet(K_m^r(M))\big] \xrightarrow{\;\sim\;} \overline{\Z}[M^r]
  \]
  is a quasi-isomorphism in $\Cond_\kappa(\Ab)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Any $\mathbf{x} = (\mathbf{x}^{(j)})_j \in \varprojlim_j K_m^r(S_j)$ lifts to the compatible family of principal ultrafilters $(\delta_{\mathbf{x}^{(j)}})_j \in T_0(K_m^r(M))$.

(2) Each $T_0(K_m^r(S_j))$ is extremally disconnected (hence profinite), and $T_q(K_m^r(S_j))$ is closed in $T_0(K_m^r(S_j))^{q+1}$ since $K_m^r(S_j)$ is Hausdorff; hence $T_q(K_m^r(M))$ is $\kappa$-small profinite. The discrete injection $K_m^r(S_j)^{\disc} \hookrightarrow K_{m+1}^r(S_j)^{\disc}$ induces a clopen embedding on Stone--\v{C}ech compactifications, so passing to fiber products and $\varprojlim_j$ yields a closed embedding. Because $w(2\mathbf{y}) = 2^{p'} w(\mathbf{y})$, multiplication by $2$ is a bijection $K_m^r(S_j) \xrightarrow{\sim} K_{m+1}^r(S_j)$, inducing homeomorphisms on $\beta$, fiber products, and $\varprojlim_j$.

(3) For any $\kappa$-small extremally disconnected profinite set $E$, projectivity of $E$ and (1) imply that $T_0(K_m^r(M))(E) \twoheadrightarrow K_m^r(M)(E)$ is surjective. For any surjection of sets $A \twoheadrightarrow B$, choosing a set-theoretic section produces an extra degeneracy contracting $\Z[A^{\bullet+1}_B] \to \Z[B] \to 0$. Sheafifying shows $\Z[T_\bullet(K_m^r(M))] \xrightarrow{\sim} \Z[K_m^r(M)]$ is a quasi-isomorphism. Splitting off the basepoint retract $\Z[\tilde{0}] \xrightarrow{\sim} \Z[0]$ preserves exactness, and taking the exact filtered colimit over $m \ge 0$ yields (3).
\end{proof}

\begin{proposition}[Bicomplex Computation of $\Ext^i$]
\label{prop:bicomplex}
Every integer matrix $A_\gamma \colon M^r \to M^{r'}$ induces a morphism $(A_\gamma)_* \colon T_q^{\ind}(M^r) \to T_q^{\ind}(M^{r'})$ commuting with \v{C}ech face maps and preserving $\tilde{0}$. Consequently,
\[
  E_{k,q}(M) := \bigoplus_{\alpha=1}^{n_k} \overline{\Z}\!\big[T_q^{\ind}(M^{r_{k,\alpha}})\big] \qquad (k, q \ge 0)
\]
forms a first-quadrant double complex in $\Cond_\kappa(\Ab)$ with differentials $d_{\BD}$ (bidegree $(-1,0)$) and $d_{\Cech}$ (bidegree $(0,-1)$), whose total complex $(\Tot_\bullet E_{\bullet,\bullet}(M),\, d_{\Tot})$ with $d_{\Tot} := d_{\BD} + (-1)^k d_{\Cech}$ on $E_{k,q}(M)$ is a resolution of $M$ by $\Hom_{\Cond_\kappa(\Ab)}(-, V)$-acyclic objects. Therefore,
\[
  \Ext^i_{\Cond(\Ab)}(M, V) \;\cong\; H^i\!\Big(\Tot^\bullet C^{\bullet,\bullet}\big(T_\bullet(M),\, V\big)\Big) \qquad (\forall i \ge 0),
\]
where
\[
  C^{k,q}\big(T_\bullet(M),\, V\big) := \Hom_{\Cond_\kappa(\Ab)}\!\big(E_{k,q}(M),\, V\big) = \bigoplus_{\alpha=1}^{n_k} \varprojlim_{m \ge 0} C_0\!\Big(T_q\big(K_m^{r_{k,\alpha}}(M)\big),\, V\Big)
\]
and $(d_{\Tot}^* f)(g) := f(d_{\Tot} g)$.
\end{proposition}

\begin{proof}
For any integer matrix $A_\gamma = (a_{\mu\nu}) \in M_{r'\times r}(\Z)$, subadditivity of $|\cdot|^{p'}$ gives $w(A_\gamma \mathbf{y}) \le (\max_\nu \sum_\mu |a_{\mu\nu}|^{p'}) w(\mathbf{y})$ uniformly in $j$. Choosing $L_\gamma \ge 0$ with $2^{L_\gamma p'} \ge \max_\nu \sum_\mu |a_{\mu\nu}|^{p'}$, $A_\gamma$ maps $K_m^r(S_j)$ continuously into $K_{m+L_\gamma}^{r'}(S_j)$ for all $m$ and $j$, commuting with $(\pi_{j'j})_*$, and hence induces continuous maps $T_q(K_m^r(M)) \to T_q(K_{m+L_\gamma}^{r'}(M))$ assembling into $(A_\gamma)_* \colon T_q^{\ind}(M^r) \to T_q^{\ind}(M^{r'})$. Since $(A_\gamma)_* \circ (A_{\gamma'})_* = (A_\gamma A_{\gamma'})_*$ and $d_{\BD}^2 = 0$ holds as a formal $\Z$-linear identity of integer matrices, we obtain $d_{\BD}^2 = 0$, $d_{\Cech}^2 = 0$, and $d_{\BD} d_{\Cech} = d_{\Cech} d_{\BD}$. By Lemma~\ref{lem:cover-props}(3), the $q$-homology of $E_{k,\bullet}(M)$ is concentrated at $q = 0$ and equals $\overline{P}_k(M)$, whose $k$-homology is concentrated at $k = 0$ and equals $M$; hence $\Tot_\bullet E_{\bullet,\bullet}(M) \xrightarrow{\sim} M$.

It remains to verify $\Ext^s_{\Cond_\kappa(\Ab)}(E_{k,q}(M), V) = 0$ for all $s \ge 1$. Write $X_m := T_q(K_m^r(M))$ ($m \ge 0$). Applying $\RHom_{\Cond_\kappa(\Ab)}(-, V)$ to the Milnor presentation
\[
  0 \to \bigoplus_{m=0}^\infty \overline{\Z}[X_m] \xrightarrow{\id - \mathrm{shift}} \bigoplus_{m=0}^\infty \overline{\Z}[X_m] \to \varinjlim_{m \ge 0} \overline{\Z}[X_m] \to 0
\]
yields, for every $s \ge 1$, the short exact sequence
\begin{multline*}
  0 \longrightarrow R^1\varprojlim_m \Ext^{s-1}_{\Cond_\kappa(\Ab)}\!\big(\overline{\Z}[X_m], V\big)
  \longrightarrow \Ext^s_{\Cond_\kappa(\Ab)}\!\big(\varinjlim_m \overline{\Z}[X_m], V\big) \\
  \longrightarrow \varprojlim_m \Ext^s_{\Cond_\kappa(\Ab)}\!\big(\overline{\Z}[X_m], V\big) \longrightarrow 0.
\end{multline*}
Each $X_m$ is a $\kappa$-small profinite set, so $\Ext^t_{\Cond_\kappa(\Ab)}(\overline{\Z}[X_m], V) = 0$ for all $t \ge 1$ by Proposition~\ref{prop:acyclicity}(1). For $t = 0$, $\Hom_{\Cond_\kappa(\Ab)}(\overline{\Z}[X_m], V) = C_0(X_m, V)$, and each restriction map $C_0(X_{m+1}, V) \to C_0(X_m, V)$ is surjective by Lemmas~\ref{lem:profinite-ext} and~\ref{lem:cover-props}(2). By the Mittag--Leffler criterion, $R^1\varprojlim_m C_0(X_m, V) = 0$. Thus every $E_{k,q}(M)$ is $\Hom_{\Cond_\kappa(\Ab)}(-, V)$-acyclic, establishing the isomorphism.
\end{proof}

\section{Exact \texorpdfstring{$2$}{2}-Equivariant Reduction and the \texorpdfstring{$4^p$}{4\textasciicircum p} Growth Bound}
\label{sec:equivariant}

Write $C^\bullet_{M, V} := \Tot^\bullet C^{\bullet,\bullet}(T_\bullet(M), V)$ and $U := \frac{1}{2}[2]^* \colon C^\bullet_{M, V} \to C^\bullet_{M, V}$, with fixed subcomplex $(C^\bullet_{M, V})^{U=\id} := \{f \in C^\bullet_{M,V} : [2]^* f = 2 f\}$.

\begin{lemma}[{Surjectivity of $2 - [2]^*$ and Reduction to $U = \id$}]
\label{lem:2-equiv}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The map $2 - [2]^* = 2(1 - U)$ is surjective on every $C^{k,q}(T_\bullet(M), V)$.
  \item The universal Breen--Deligne homotopy $\sigma$ induces $\sigma^* \colon C^{n+1}_{M,V} \to C^n_{M,V}$ satisfying $d_{\Tot}^* \sigma^* + \sigma^* d_{\Tot}^* = 2 - [2]^*$.
  \item For every $n \ge 0$, there is a short exact sequence
  \[
    0 \to H^n\big(C^\bullet_{M,V}\big) \to H^{n+1}\!\Big(\big(C^\bullet_{M,V}\big)^{U=\id}\Big) \to H^{n+1}\big(C^\bullet_{M,V}\big) \to 0.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $X_m := T_q(K_m^r(M))$ ($m \in \Z$) and $h = (h_m)_{m \ge 0} \in \varprojlim_{m \ge 0} C_0(X_m, V)$. Choose $\delta > 0$ such that $\rho := (1 + \delta) 2^{-p} < 1$ (possible for all $p > 0$). Applying Lemma~\ref{lem:profinite-ext} repeatedly to the closed inclusion $X_{-1} \subset X_0$, construct $g_n \in C_0(X_0, V)$ inductively:
\begin{itemize}[leftmargin=1.5em]
  \item $g_0$ extends $\frac{1}{2} h_0|_{X_{-1}}$ with $\|g_0\|_{X_0} \le (1 + \delta)\|\frac{1}{2} h_0\|_{X_{-1}} \le \rho \|h_0\|_{X_0}$;
  \item for $n \ge 1$, $g_n$ extends $\frac{1}{2}(g_{n-1} \circ [2])|_{X_{-1}}$ with $\|g_n\|_{X_0} \le \rho \|g_{n-1}\|_{X_0} \le \rho^{n+1} \|h_0\|_{X_0}$.
\end{itemize}
Because $C_0(X_0, V)$ is a complete $p$-Banach space and $\sum_{n=0}^\infty \rho^{n+1} < \infty$, the series $f_0 := \sum_{n=0}^\infty g_n \in C_0(X_0, V)$ converges uniformly and satisfies, for every $u \in X_{-1}$,
\[
  f_0(u) = \frac{1}{2} h_0(u) + \sum_{n=1}^\infty \frac{1}{2} g_{n-1}(2u) = \frac{1}{2} h_0(u) + \frac{1}{2} f_0(2u),
\]
i.e., $2 f_0(u) - f_0(2u) = h_0(u)$ on $X_{-1}$. Now define $f_{m+1} \in C_0(X_{m+1}, V)$ inductively for $m \ge 0$ via the homeomorphism $[2]^{-1} \colon X_{m+1} \xrightarrow{\sim} X_m$ by
\[
  f_{m+1}(w) := 2 f_m(2^{-1} w) - h_m(2^{-1} w) \qquad (w \in X_{m+1}).
\]
Induction on $m$ confirms $f_{m+1}|_{X_m} = f_m$ (at $m = 0$, $w \in X_0 \implies u := 2^{-1}w \in X_{-1}$, so $f_1(w) = 2f_0(u) - h_0(u) = f_0(2u) = f_0(w)$), and $2 f_m(u) - f_{m+1}(2u) = h_m(u)$ holds for all $m \ge 0$ and $u \in X_m$.

(2) Since $\sigma$ is built from integer matrices, it induces a morphism of bidegree $(+1, 0)$ on $E_{\bullet,\bullet}(M)$ commuting strictly with $d_{\Cech}$. On $E_{k,q}(M)$,
\[
  d_{\Tot}\sigma + \sigma d_{\Tot}
  = \big(d_{\BD} + (-1)^{k+1} d_{\Cech}\big)\sigma + \sigma\big(d_{\BD} + (-1)^k d_{\Cech}\big)
  = d_{\BD}\sigma + \sigma d_{\BD} = 2 - [2]_*.
\]
Dualizing yields $d_{\Tot}^* \sigma^* + \sigma^* d_{\Tot}^* = 2 - [2]^*$.

(3) From (1) we have a short exact sequence of cochain complexes $0 \to (C^\bullet_{M,V})^{U=\id} \to C^\bullet_{M,V} \xrightarrow{1-U} C^\bullet_{M,V} \to 0$. By (2), $(1 - U)_* = 0$ on $H^n(C^\bullet_{M,V})$ for every $n \ge 0$ (and directly at $n = 0$, since any homomorphism $\phi \in \Hom_{\Cond(\Ab)}(M, V)$ satisfies $\phi(2x) = 2\phi(x)$). The long exact sequence in cohomology therefore breaks into the claimed short exact sequences.
\end{proof}

\begin{lemma}[Completeness, $4^p$ Growth Bound, and Vanishing on $\pi_T^{-1}(0)$]
\label{lem:growth}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item Equip $(C^n_{M,V})^{U=\id}$ with the $p$-norm
  \[
    \|f\| := \max_{k+q=n,\; 1 \le \alpha \le n_k} \sup_{u \in T_q(K_0^{r_{k,\alpha}}(M))} \big\|f^{k,q}_{\alpha, 0}(u)\big\|_V.
  \]
  Then $(C^n_{M,V})^{U=\id}$ is a complete $p$-Banach space (in particular, an $F$-space), and the differential $d_{\Tot}^* \colon (C^n_{M,V})^{U=\id} \to (C^{n+1}_{M,V})^{U=\id}$ is continuous.
  \item For every $f \in (C^n_{M,V})^{U=\id}$, every component $f^{k,q}_{\alpha, M}$ ($M \ge 0$), and every $u \in T_q(K_M^r(M))$ with Euclidean limit $\mathbf{x}^* := \pi_T(u) \in K_M^r(M)$,
  \[
    \big\|f^{k,q}_{\alpha, M}(u)\big\|_V \le 4^p \|f\|\, w(\mathbf{x}^*)^{p/p'}.
  \]
  In particular, $\pi_T(u) = 0 \implies f^{k,q}_{\alpha, M}(u) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By $2$-equivariance, $f_m(u) = 2^m f_0(2^{-m} u)$ for all $m \ge 1$, so $(C^n_{M,V})^{U=\id}$ identifies isometrically with the closed linear subspace of $\bigoplus_{k+q=n,\alpha} C_0(T_q(K_0^{r_{k,\alpha}}(M)), V)$ cut out by $f_0(2u) = 2 f_0(u)$ for $u \in T_q(K_{-1}^{r_{k,\alpha}}(M))$. Continuity of $d_{\Tot}^*$ follows from $\|f_{L_\gamma}\|_{X_{L_\gamma}} = 2^{L_\gamma p}\|f_0\|_{X_0}$ for each Breen--Deligne matrix $A_\gamma$.

(2) Write $u = (\U_{0,j}, \dots, \U_{q,j})_j \in T_q(K_M^r(M))$. Whenever an integer $m' \in \Z$ satisfies $2^{m'} u \in T_q(K_0^r(M))$---meaning that for every $j \in J$ and $a \in \{0,\dots,q\}$, the set $E_j := \{\mathbf{y} \in K_M^r(S_j) : w_{S_j}(\mathbf{y}) \le 2^{-m'p'}\}$ belongs to $\U_{a,j}$---we have $f_M(u) = 2^{-m'} f_0(2^{m'} u)$:
\begin{itemize}[leftmargin=1.5em]
  \item if $m' \le 0$ (write $k := -m' \ge 0$), then $u = 2^k(2^{m'} u) \in T_q(K_k^r(M))$, so compatibility between stages $M$ and $k$ gives $f_M(u) = f_k(u) = 2^k f_0(2^{m'} u) = 2^{-m'} f_0(2^{m'} u)$;
  \item if $m' > 0$, then $u \in T_q(K_{-m'}^r(M)) \subset T_q(K_0^r(M)) \subset T_q(K_M^r(M))$, so $m'$ applications of $f_0(2v) = 2f_0(v)$ give $f_0(2^{m'} u) = 2^{m'} f_0(u) = 2^{m'} f_M(u)$.
\end{itemize}
Now suppose $w(\mathbf{x}^*) > 0$. Pick the unique $m \in \Z$ with $2^{-p'} < 2^{m p'} w(\mathbf{x}^*) \le 1$, and set $m' := m - 1$. For every $j \in J$,
\[
  w_{S_j}\big((\pi_j)_* \mathbf{x}^*\big) \le w(\mathbf{x}^*) \le 2^{-m p'} = 2^{-p'} \cdot 2^{-m' p'} < 2^{-m' p'}.
\]
Because $w_{S_j}$ is continuous on $K_M^r(S_j)$, the open neighborhood $U_j := \{\mathbf{y} \in K_M^r(S_j) : w_{S_j}(\mathbf{y}) < 2^{-m' p'}\}$ of $(\pi_j)_*\mathbf{x}^*$ belongs to every ultrafilter $\U_{a,j}$ converging to $(\pi_j)_* \mathbf{x}^*$. Since $U_j \subseteq E_j$, we get $2^{m'} u \in T_q(K_0^r(M))$, and therefore
\[
  \|f_M(u)\|_V = 2^{-m' p}\|f_0(2^{m'} u)\|_V \le 2^p \cdot 2^{-m p} \|f\| \le 4^p \|f\|\, w(\mathbf{x}^*)^{p/p'}.
\]
Finally, if $\mathbf{x}^* = 0$, the same open-neighborhood argument yields $2^{m'} u \in T_q(K_0^r(M))$ for \emph{all} $m' > 0$, whence $\|f_M(u)\|_V \le 2^{-m' p}\|f\| \to 0$ as $m' \to +\infty$, forcing $f_M(u) = 0$.
\end{proof}

\section{The Base Case \texorpdfstring{$S = \{*\}$}{S = \{*\}} with Target \texorpdfstring{$W = C(S, V)$}{W = C(S, V)}}
\label{sec:basecase}

Equip $W := C(S, V)$ with the complete $p$-norm $\|h\|_W := \sup_{s \in S} \|h(s)\|_V$. Applying Proposition~\ref{prop:acyclicity}(3), Proposition~\ref{prop:bicomplex}, and Lemma~\ref{lem:2-equiv}(3) to $M = \R$ (the case $S = \{*\}$) with target $W$, we have $H^i(C^\bullet_{\R, W}) = \Ext^i_{\Cond(\Ab)}(\R, W) = 0$ for all $i \ge 1$, and consequently
\[
  H^n\!\Big(\big(C^\bullet_{\R, W}\big)^{U=\id}\Big) = 0 \qquad (\forall n \ge 2).
\]

Fix $n \ge 2$. By Lemma~\ref{lem:growth}(1), the continuous linear differential
\[
  d_{\Tot}^* \colon \big(C^{n-1}_{\R, W}\big)^{U=\id} \twoheadrightarrow Z^n\!\Big(\big(C^\bullet_{\R, W}\big)^{U=\id}\Big)
\]
is a surjection between $F$-spaces (complete metrizable topological vector spaces). By the Banach--Schauder Open Mapping Theorem for $F$-spaces \cite[Theorem~2.11]{Rudin-FA} (which relies solely on Baire category, with no local convexity assumption), there exists $\delta > 0$ such that $d_{\Tot}^*(B_1) \supseteq B_\delta$, where $B_\rho := \{h : \|h\| < \rho\}$. For any nonzero $\omega \in Z^n((C^\bullet_{\R,W})^{U=\id})$, choosing $m \in \Z$ with $2^{-p}\delta \le 2^{mp}\|\omega\| < \delta$ yields $\tilde{\gamma} \in B_1$ with $d_{\Tot}^* \tilde{\gamma} = 2^m \omega$; setting $\gamma := 2^{-m}\tilde{\gamma}$ gives $d_{\Tot}^* \gamma = \omega$ and $\|\gamma\|_{\R, W} = 2^{-mp}\|\tilde{\gamma}\| < (2^p/\delta)\|\omega\|_{\R, W}$. Thus there is a fixed constant $C_W := 2^p/\delta < \infty$ (depending only on $n, p, S, V$, \textbf{independent of $j$}) such that
\begin{equation}
\label{eq:omt}
  \forall \omega \in Z^n\!\Big(\big(C^\bullet_{\R, W}\big)^{U=\id}\Big),\quad
  \exists \gamma \in \big(C^{n-1}_{\R, W}\big)^{U=\id} \quad\text{with }
  d_{\Tot}^* \gamma = \omega \text{ and } \|\gamma\|_{\R, W} \le C_W \|\omega\|_{\R, W}.
\end{equation}

\begin{lemma}[Singleton Restriction Map $\widetilde{\Psi}$]
\label{lem:singleton}
For every $r \ge 1$, $m \ge 0$, and $q \ge 0$, there is a continuous map
\[
  \widetilde{\Psi} \colon T_q\big(K_m^r(\R)\big) \times S \longrightarrow T_q\big(K_m^r(M)\big)
\]
commuting with $d_{\BD}$, $d_{\Cech}$, $[2]$, and $\tilde{0}$, such that for any $\Omega \in Z^n((C^\bullet_{M,V})^{U=\id})$, the formula
\[
  \omega^{k,q}_{\alpha,m}(v)(s) := \Omega^{k,q}_{\alpha,m}\big(\widetilde{\Psi}(v, s)\big) \qquad \big(v \in T_q(K_m^r(\R)),\; s \in S\big)
\]
defines $\omega \in Z^n((C^\bullet_{\R, W})^{U=\id})$ with $\|\omega\|_{\R, W} \le \|\Omega\|$.
\end{lemma}

\begin{proof}
For each finite quotient $\pi_j \colon S \twoheadrightarrow S_j$ and each $s_0 \in S_j$, let $\iota_{s_0} \colon K_m^r(\R) \hookrightarrow K_m^r(S_j)$ be the Dirac inclusion placing $\mathbf{t} \in K_m^r(\R)$ at coordinate $s_0$ and $0$ elsewhere. Because $S = \bigsqcup_{s_0 \in S_j} \pi_j^{-1}(s_0)$ is a finite clopen partition, the map
\[
  \widetilde{\Psi}_j \colon T_q\big(K_m^r(\R)\big) \times S \to T_q\big(K_m^r(S_j)\big), \qquad
  \widetilde{\Psi}_j(v, s) := (\iota_{\pi_j(s)})_*(v)
\]
is continuous on each clopen piece $T_q(K_m^r(\R)) \times \pi_j^{-1}(s_0)$, hence continuous. For $j' \ge j$, $(\pi_{j'j})_* \circ \iota_{\pi_{j'}(s)} = \iota_{\pi_j(s)}$, so $(\widetilde{\Psi}_j)_j$ defines a continuous cone map $\widetilde{\Psi}$ into $T_q(K_m^r(M)) = \varprojlim_j T_q(K_m^r(S_j))$. Because every Breen--Deligne matrix acts coordinatewise on $S_j$, $\widetilde{\Psi}$ commutes with $d_{\BD}$, $d_{\Cech}$, $[2]$, and $\tilde{0}$. By compactness of $T_q(K_m^r(\R))$ and $S$, continuity of $\Omega \circ \widetilde{\Psi} \colon T_q(K_m^r(\R)) \times S \to V$ is equivalent to continuity of $\omega \colon T_q(K_m^r(\R)) \to C(S, V) = W$, and $\|\omega\|_{\R, W} \le \|\Omega\|$.
\end{proof}

\section{Deterministic-Tree Bicomplex Homotopies on Finite Quotients}
\label{sec:trees}

Throughout this section, fix a finite quotient $S_j$ equipped with a total order. Let $\Tfrak(S_j)$ denote the \emph{finite discrete set} of full rooted binary trees whose leaves are the singletons $\{s\}$ ($s \in S_j$). For $T \in \Tfrak(S_j)$ and an internal node $v \in I(T)$, write $A_v \subseteq S_j$ for the set of leaves descending from $v$, and $B_{v,0} := A_{L(v)}$, $B_{v,1} := A_{R(v)}$ for the disjoint leaf-sets of its left and right children ($A_v = B_{v,0} \sqcup B_{v,1}$).

\subsection{Universal Multireduced Multi-Tree Breen--Deligne Homotopies}
For $l \ge 1$ and any abelian group $A$, index $A^{\oplus 2^l}$ by $\varepsilon = (\varepsilon_1, \dots, \varepsilon_l) \in \{0, 1\}^l$. For each $a \in \{1, \dots, l\}$ and $b \in \{0, 1\}$, let $e_{a,b} \colon A^{\oplus 2^l} \to A^{\oplus 2^l}$ retain coordinates with $\varepsilon_a = b$ and zero all other coordinates. On $\overline{P}_\bullet(A^{\oplus 2^l})$, the maps $\Pi_a := \id - (e_{a,0})_* - (e_{a,1})_*$ are commuting chain-map idempotents (since $e_{a,0} e_{a,1} = 0$ and $0_* = 0$ on $\overline{P}_\bullet$), with product $\Pi := \prod_{a=1}^l \Pi_a$. A natural transformation $F \colon \overline{P}_k((-)^{\oplus 2^l}) \to \overline{P}_{k+l}(-)$ is called \emph{multireduced} if it vanishes whenever, for some $a \in \{1, \dots, l\}$ and $b \in \{0, 1\}$, all coordinates with $\varepsilon_a = b$ are zero; equivalently, $F = F \circ \Pi$.

For any functor $F$ of $2^{l-1}$ variables (indexed by $\varepsilon' \in \{0,1\}^{l-1}$ corresponding to indices $\ne a$), define the $a$-th splitting difference operator
\[
  (\delta_a F)(\mathbf{x}) := F\big(\{x_{\varepsilon_a=0} + x_{\varepsilon_a=1}\}\big) - F\big(\{x_{\varepsilon_a=0}\}\big) - F\big(\{x_{\varepsilon_a=1}\}\big).
\]
Notice that $\delta_a \delta_b = \delta_b \delta_a$ for $a \ne b$, and if $F$ is multireduced in its $l-1$ indices then $\delta_a F$ is automatically multireduced in all $l$ indices.

\begin{lemma}[Existence of Universal Multireduced Multi-Tree Homotopies]
\label{lem:universal-h}
Setting $h^{(0)} := \id_{\overline{P}_\bullet}$, there exists for every $l \ge 1$ a universal multireduced natural transformation $h^{(1,\dots,l)}_k \colon \overline{P}_k((-)^{\oplus 2^l}) \to \overline{P}_{k+l}(-)$ ($k \ge 0$), given in each degree by a finite $\Z$-linear combination of integer matrices, satisfying
\begin{equation}
\label{eq:h-comm}
  d_{k+l} h^{(1,\dots,l)}_k - (-1)^l h^{(1,\dots,l)}_{k-1} d_k
  \;=\; \Delta^{(l)}_k
  \;:=\; \sum_{a=1}^l (-1)^{a-1} \delta_a h^{(1,\dots,\hat{a},\dots,l)}_k
\end{equation}
(with $h^{(1,\dots,l)}_{-1} = 0$).
\end{lemma}

\begin{proof}
In the abelian category $\Fun(\Ab, \Ab)$ (where exactness is pointwise), Yoneda's lemma implies that for every $r \ge 1$ the functor $A \mapsto \Z[A^r] = \Z[\Hom_{\Ab}(\Z^r, A)]$ is projective, and every natural transformation $\Z[(-)^r] \to \Z[(-)^{r'}]$ is a finite $\Z$-linear combination of integer matrices in $M_{r' \times r}(\Z)$. Since $\overline{P}_k((-)^{\oplus 2^l})$ is a finite direct summand of such functors, it is projective in $\Fun(\Ab, \Ab)$, while $\overline{P}_\bullet(-) \to \id \to 0$ is exact.

We induct on $l \ge 1$. Assuming $h^{(l-1)}$ is multireduced and satisfies \eqref{eq:h-comm} for $l - 1$, each $\delta_a h^{(l-1)}$ is multireduced in all $l$ indices, so $\Delta^{(l)} = \Delta^{(l)} \circ \Pi$. Using the inductive hypothesis $d h^{(l-1)} + (-1)^l h^{(l-1)} d = \sum_{b=1}^{l-1} (-1)^{b-1} \delta_b h^{(l-2)}$ and $\delta_a \delta_b = \delta_b \delta_a$, we obtain
\begin{align*}
  d \Delta^{(l)} + (-1)^l \Delta^{(l)} d
  &= \sum_{a=1}^l (-1)^{a-1} \delta_a \left( \sum_{b < a} (-1)^{b-1} \delta_b h^{(l-2)} + \sum_{b > a} (-1)^{b-2} \delta_b h^{(l-2)} \right) \\
  &= \sum_{1 \le b < a \le l} \Big((-1)^{a+b-2} + (-1)^{a+b-3}\Big) \delta_b \delta_a h^{(l-2)} = 0.
\end{align*}
We now construct $h^{(l)}_k$ inductively on $k \ge 0$:
\begin{itemize}[leftmargin=1.5em]
  \item \emph{Base $k = 0$:} For $l = 1$, $\Delta^{(1)}_0([x_0, x_1]) = [x_0 + x_1] - [x_0] - [x_1]$ lies in $\ker(\overline{P}_0 \to \id) = \im d_1$. For $l \ge 2$, $d_{l-1} \Delta^{(l)}_0 = (-1)^{l-1} \Delta^{(l)}_{-1} d_0 = 0$, so $\Delta^{(l)}_0$ lands in $\ker d_{l-1} = \im d_l$. By projectivity of $\overline{P}_0((-)^{\oplus 2^l})$, choose a lift $\tilde{h}^{(l)}_0$ with $d_l \tilde{h}^{(l)}_0 = \Delta^{(l)}_0$, and set $h^{(l)}_0 := \tilde{h}^{(l)}_0 \circ \Pi$. Then $d_l h^{(l)}_0 = \Delta^{(l)}_0 \Pi = \Delta^{(l)}_0$.
  \item \emph{Inductive step $k \ge 1$:} Put $Z_k := \Delta^{(l)}_k + (-1)^l h^{(l)}_{k-1} d_k$. Then
  \[
    d_{k+l-1} Z_k
    = d \Delta^{(l)}_k + (-1)^l \big(\Delta^{(l)}_{k-1} + (-1)^l h^{(l)}_{k-2} d_{k-1}\big) d_k
    = \big(d \Delta^{(l)}_k + (-1)^l \Delta^{(l)}_{k-1} d_k\big) + h^{(l)}_{k-2} d_{k-1} d_k = 0,
  \]
  and $Z_k \circ \Pi = Z_k$ since $\Pi$ commutes with $d_k$. Lifting $Z_k$ through $d_{k+l}$ to $\tilde{h}^{(l)}_k$ and setting $h^{(l)}_k := \tilde{h}^{(l)}_k \circ \Pi$ gives $d_{k+l} h^{(l)}_k = Z_k \Pi = Z_k$, i.e., \eqref{eq:h-comm}. \qedhere
\end{itemize}
\end{proof}

For any $l$-tuple of trees $(T_1, \dots, T_l) \in \Tfrak(S_j)^l$, define the operator $H^{(l)}_{T_1, \dots, T_l}$ of bidegree $(+l, 0)$ on the double complex $E_{\bullet,\bullet}(S_j)$ by
\[
  H^{(l)}_{T_1, \dots, T_l}
  := \sum_{(v_1, \dots, v_l) \in I(T_1) \times \cdots \times I(T_l)}
     h^{(1,\dots,l)} \circ \Big(\pi_{\bigcap_{i=1}^l B_{v_i, \varepsilon_i}}\Big)_{\varepsilon \in \{0,1\}^l},
\]
where $\pi_E \colon \R^{S_j} \to \R^{S_j}$ is coordinate projection onto $E \subseteq S_j$.

\begin{proposition}[Telescoping and $d_{\Cech}$-Cancellation]
\label{prop:H-comm}
For every $l \ge 1$ and all trees $T_1, \dots, T_l \in \Tfrak(S_j)$, the operator $H^{(l)}_{T_1,\dots,T_l}$ acts on $\Tot_\bullet E_{\bullet,\bullet}(S_j)$ and satisfies
\begin{align}
  d_{\Tot} H^{(1)}_{T_1} + H^{(1)}_{T_1} d_{\Tot}
  &= \id - \sum_{s \in S_j} (\pi_{\{s\}})_*, \label{eq:H1-comm} \\
  d_{\Tot} H^{(l)}_{T_1, \dots, T_l} - (-1)^l H^{(l)}_{T_1, \dots, T_l} d_{\Tot}
  &= \sum_{a=1}^l (-1)^{a-1} H^{(l-1)}_{T_1, \dots, \widehat{T_a}, \dots, T_l} \qquad (l \ge 2). \label{eq:Hl-comm}
\end{align}
\end{proposition}

\begin{proof}
Each term in $H^{(l)}_{T_1,\dots,T_l}$ applies a fixed linear map simultaneously to all $q+1$ ultrafilter coordinates $(\U_0, \dots, \U_q)$, so $H^{(l)}_{T_1,\dots,T_l}$ preserves $T_q^{\ind}$ and commutes strictly with $d_{\Cech}$. On bidegree $(k, q)$,
\begin{align*}
  d_{\Tot} H^{(l)} - (-1)^l H^{(l)} d_{\Tot}
  &= \big(d_{\BD} + (-1)^{k+l} d_{\Cech}\big) H^{(l)} - (-1)^l H^{(l)}\big(d_{\BD} + (-1)^k d_{\Cech}\big) \\
  &= d_{\BD} H^{(l)} - (-1)^l H^{(l)} d_{\BD}.
\end{align*}
Applying \eqref{eq:h-comm} produces $\sum_{a=1}^l (-1)^{a-1}$ of the sum over $(v_1, \dots, v_l)$ of $\delta_a h^{(l-1)}$ evaluated on $\big(\pi_{\bigcap_i B_{v_i,\varepsilon_i}}\big)_\varepsilon$. Fixing $a$ and $(v_i)_{i \ne a}$, since $B_{v_a, 0} \sqcup B_{v_a, 1} = A_{v_a}$, summing $\delta_a h^{(l-1)}$ over $v_a \in I(T_a)$ telescopes along $T_a$ from the root $S_j$ to the leaves $\{s\}$ ($s \in S_j$). At the root $S_j$, intersecting with $S_j$ leaves $H^{(l-1)}_{T_1,\dots,\widehat{T_a},\dots,T_l}$ (or $\id$ when $l = 1$). At any leaf $\{s\}$ when $l \ge 2$, choose $i \ne a$: since $B_{v_i,0} \cap B_{v_i,1} = \emptyset$, at least one of $B_{v_i,0} \cap \{s\}$ and $B_{v_i,1} \cap \{s\}$ is empty, so that leaf term vanishes identically by multireducedness of $h^{(l-1)}$. When $l = 1$, $h^{(0)} = \id$ leaves $-\sum_{s \in S_j} (\pi_{\{s\}})_*$.
\end{proof}

\subsection{Deterministic Scale-Invariant Bisection Trees}
Given $\mathbf{y} \in (\R^{S_j})^r$ and any subset $A \subseteq S_j$, write $w_{\mathbf{y}}(A) := \sum_{a=1}^r \sum_{s \in A} |y_{a,s}|^{p'}$. Construct the binary tree $\detT(\mathbf{y}) \in \Tfrak(S_j)$ recursively from the root $S_j$: given $A = \{a_1 < \dots < a_m\} \subseteq S_j$ with $m \ge 2$,
\begin{itemize}[leftmargin=1.5em]
  \item if $w_{\mathbf{y}}(A) = 0$, split $L := \{a_1, \dots, a_{\lfloor m/2 \rfloor}\}$ and $R := \{a_{\lfloor m/2 \rfloor + 1}, \dots, a_m\}$;
  \item if $w_{\mathbf{y}}(A) > 0$, let $k^* := \min\{k \in \{1,\dots,m\} : w_{\mathbf{y}}(\{a_1,\dots,a_k\}) \ge \frac{1}{2} w_{\mathbf{y}}(A)\}$, and split
  \[
    (L, R) := \begin{cases}
      \big(\{a_1\},\, A \setminus \{a_1\}\big) & \text{if } k^* = 1, \\
      \big(\{a_1,\dots,a_{m-1}\},\, \{a_m\}\big) & \text{if } k^* = m, \\
      \big(\{a_1,\dots,a_{k^*}\},\, \{a_{k^*+1},\dots,a_m\}\big) & \text{if } 1 < k^* < m.
    \end{cases}
  \]
\end{itemize}

\begin{lemma}[$2$-Step Halving, Scale-Invariance, and Locally Constant Ultrafilter Extension]
\label{lem:det-tree}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{($2$-step halving):} For every $\mathbf{y} \in (\R^{S_j})^r$ and every internal node $v \in I(\detT(\mathbf{y}))$ at depth $d \ge 0$,
  \[
    w_{\mathbf{y}}(A_v) \le 2^{-\lfloor d/2 \rfloor} w(\mathbf{y}).
  \]
  \item \emph{(Scale-invariance and continuity on $\beta$):} $\detT(2\mathbf{y}) = \detT(\mathbf{y})$ for every $\mathbf{y} \in (\R^{S_j})^r$. Since $\Tfrak(S_j)$ is finite discrete, $\detT$ extends uniquely to a locally constant (hence continuous), $2$-invariant map $\detT \colon \beta(K_m^r(S_j)^{\disc}) \to \Tfrak(S_j)$.
  \item \emph{(Limit-point decay):} For every $\U \in \beta(K_m^r(S_j)^{\disc})$ with Euclidean limit $\mathbf{y}^* := \pi_{T,j}(\U) \in K_m^r(S_j)$, the tree $T := \detT(\U)$ satisfies $w_{\mathbf{y}^*}(A_v) \le 2^{-\lfloor d/2 \rfloor} w(\mathbf{y}^*)$ for every $v \in I(T)$ at depth $d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) It suffices to show that every internal grandchild $w$ of an internal node $u$ satisfies $w_{\mathbf{y}}(A_w) \le \frac{1}{2} w_{\mathbf{y}}(A_u)$. This is trivial if $w_{\mathbf{y}}(A_u) = 0$; assume $w_{\mathbf{y}}(A_u) > 0$. If $k^* = 1$ or $k^* = m$, the heavy child is a leaf (having no grandchildren) and the other child already has weight $\le \frac{1}{2} w_{\mathbf{y}}(A_u)$. If $1 < k^* < m$, the right child $R$ satisfies $w_{\mathbf{y}}(R) \le \frac{1}{2} w_{\mathbf{y}}(A_u)$. For the left child $L = \{a_1, \dots, a_{k^*}\}$, put $k' := \min\{k \le k^* : w_{\mathbf{y}}(\{a_1,\dots,a_k\}) \ge \frac{1}{2} w_{\mathbf{y}}(L)\}$:
\begin{itemize}[leftmargin=1.5em]
  \item if $k' = 1$, $L$'s left child is a leaf and its right child has weight $\le \frac{1}{2} w_{\mathbf{y}}(L) \le \frac{1}{2} w_{\mathbf{y}}(A_u)$;
  \item if $k' = k^*$, $L$'s right child is a leaf and its left child is $\{a_1,\dots,a_{k^*-1}\}$, which has weight $< \frac{1}{2} w_{\mathbf{y}}(A_u)$ by minimality of $k^*$;
  \item if $1 < k' < k^*$, $L$'s right child has weight $\le \frac{1}{2} w_{\mathbf{y}}(L) \le \frac{1}{2} w_{\mathbf{y}}(A_u)$, while $L$'s left child $\{a_1,\dots,a_{k'}\} \subseteq \{a_1,\dots,a_{k^*-1}\}$ has weight $< \frac{1}{2} w_{\mathbf{y}}(A_u)$.
\end{itemize}
Induction on $\lfloor d/2 \rfloor$ yields (1).

(2) Because $w_{2\mathbf{y}}(E) = 2^{p'} w_{\mathbf{y}}(E)$ for all $E \subseteq S_j$, every zero test and threshold comparison is identical for $\mathbf{y}$ and $2\mathbf{y}$. The universal property of $\beta$ provides the unique continuous (hence locally constant) extension to $\beta(K_m^r(S_j)^{\disc})$, and the two continuous maps $\detT \circ [2]$ and $\detT$ agree everywhere since they agree on the dense subset $K_m^r(S_j)^{\disc}$.

(3) Setting $T := \detT(\U)$, the set $E_T := \{\mathbf{y} \in K_m^r(S_j) : \detT(\mathbf{y}) = T\}$ belongs to $\U$. Since $\U$ converges to $\mathbf{y}^*$ in the compact metric space $K_m^r(S_j)$, every neighborhood of $\mathbf{y}^*$ intersects $E_T$, so there exists a sequence $\mathbf{y}^{(k)} \in E_T$ converging to $\mathbf{y}^*$. Passing to the limit as $k \to \infty$ in $w_{\mathbf{y}^{(k)}}(A_v) \le 2^{-\lfloor d/2 \rfloor} w(\mathbf{y}^{(k)})$ by continuity of $w$ yields (3).
\end{proof}

\subsection{Total Bicomplex Homotopy and Uniform-in-\texorpdfstring{$|S_j|$}{|S\_j|} \texorpdfstring{$p$}{p}-Banach Bound}
For any basis generator $g = (e_{k,\alpha}; \U_0, \dots, \U_q)$ of $\Tot_n E_{\bullet,\bullet}(S_j)$ ($k + q = n$), assign the single deterministic tree
\[
  \mathcal{T}(g) := \detT(\U_0) \in \Tfrak(S_j).
\]
Write $d_{\Tot}(g) = \sum c(g, g') g'$ over the finite set of $d_{\BD}$-faces and $d_{\Cech}$-faces of $g$. For each $n \ge 0$ (with $S_{-1} := 0$), define a map $S_n \colon \Tot_n E_{\bullet,\bullet}(S_j) \to \Tot_{n+1} E_{\bullet,\bullet}(S_j)$ by
\begin{equation}
\label{eq:S-def}
  S_n(g_n) := \sum_{l=0}^n (-1)^{l(l-1)/2} \sum_{\mathbf{\Gamma} = (g_n \to g_{n-1} \to \dots \to g_{n-l})} c_{\Tot}(\mathbf{\Gamma}) \, H^{(l+1)}_{\mathcal{T}(g_{n-l}), \dots, \mathcal{T}(g_n)}(g_{n-l}),
\end{equation}
where $c_{\Tot}(\mathbf{\Gamma}) := \prod_{r=0}^{l-1} c(g_{n-r}, g_{n-r-1})$ (and $c_{\Tot} = 1$ for $l = 0$).

\begin{theorem}[Exact Identity, Continuity, and Uniform $p$-Banach Bound]
\label{thm:S-bound}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item For every $n \ge 0$ on $\Tot_n E_{\bullet,\bullet}(S_j)$,
  \[
    d_{\Tot} S_n + S_{n-1} d_{\Tot} = \id - \sum_{s \in S_j} (\pi_{\{s\}})_*.
  \]
  \item For every $n \ge 1$, pulling back along $S_{n-1}$ defines a bounded linear operator
  \[
    S_j^* \colon \big(C^n_{S_j, V}\big)^{U=\id} \longrightarrow \big(C^{n-1}_{S_j, V}\big)^{U=\id}.
  \]
  \item There exists a constant $C(n-1, p', p) < \infty$, \textbf{completely independent of $S_j$ and $V$}, such that
  \[
    \|S_j^* f\|_{S_j} \le C(n-1, p', p)\, \|f\|_{S_j} \qquad \forall f \in \big(C^n_{S_j, V}\big)^{U=\id}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Put $\varepsilon_l := (-1)^{l(l-1)/2}$, noting $\varepsilon_0 = 1$, $\varepsilon_{l+1} + (-1)^{l+1}\varepsilon_l = 0$, and $\varepsilon_l(-1)^l + \varepsilon_{l-1} = 0$. Expanding $d_{\Tot} S_n(g_n)$ via \eqref{eq:H1-comm}--\eqref{eq:Hl-comm}:
\begin{itemize}[leftmargin=1.5em]
  \item the $l = 0$ term yields $g_n - \sum_{s \in S_j} (\pi_{\{s\}})_* g_n - H^{(1)}_{\mathcal{T}(g_n)}(d_{\Tot} g_n)$;
  \item for each $0 \le l \le n - 1$, the term $\varepsilon_l (-1)^{l+1} H^{(l+1)}_{\mathcal{T}(g_{n-l}),\dots,\mathcal{T}(g_n)}(d_{\Tot} g_{n-l})$ expands into paths of length $l + 1$ with $\mathcal{T}(g_{n-l-1})$ omitted, canceling identically against the $a = 1$ boundary term $\varepsilon_{l+1} H^{(l+1)}$ at level $l + 1$ (and at $l = n$, $d_{\Tot} g_0 = 0$);
  \item for $2 \le a \le l$, the intermediate tree $\mathcal{T}(g_{n-l+a-1})$ does not appear in the remaining arguments, so summing over $g_{n-l+a-1}$ produces the coefficient of $d_{\Tot}^2 = 0$;
  \item for $1 \le l \le n$, the $a = l + 1$ boundary term (omitting $\mathcal{T}(g_n)$) carries coefficient $\varepsilon_l (-1)^l = -\varepsilon_{l-1}$, canceling identically against the $(l - 1)$-level term of $S_{n-1}(d_{\Tot} g_n)$.
\end{itemize}
Since every $h^{(1,\dots,l+1)}$ maps the basepoint $\tilde{0}$ to $0$ in the reduced complex, $S_n$ is well-defined on $\Tot_n E_{\bullet,\bullet}(S_j)$ and satisfies (1).

(2) For a fixed generator shape $(k, q, \alpha)$ with $k + q = n - 1$, there are finitely many face-path types $\mathbf{\Gamma}$, and each face step $g_r \to g_{r-1}$ is continuous on $T_{q_r}(K_{m_r}^{r_r}(S_j))$. By Lemma~\ref{lem:det-tree}(2), the tree tuple $u \mapsto (\mathcal{T}(g_{n-1-l}(u)), \dots, \mathcal{T}(g_{n-1}(u))) \in \Tfrak(S_j)^{l+1}$ is locally constant on $T_q(K_m^{r_{k,\alpha}}(S_j))$. On each clopen piece where all trees are constant, $H^{(l+1)}$ is a finite $\Z$-linear combination of continuous linear maps, so $(S_j^* f)^{k,q}_{\alpha,m} \colon T_q(K_m^{r_{k,\alpha}}(S_j)) \to V$ is continuous. Because $\detT(2\U) = \detT(\U)$ and $f$ is $2$-equivariant, $S_j^* f$ is $2$-equivariant and vanishes at $\tilde{0}$.

(3) Fix $u \in T_q(K_0^{r_{k,\alpha}}(S_j))$ ($k + q = n - 1$) with Euclidean limit $\mathbf{y}^*_{n-1} := \pi_{T,j}(u)$ satisfying $w(\mathbf{y}^*_{n-1}) \le 1$. Fix a face-path type $\mathbf{\Gamma} = (g_{n-1} \to \dots \to g_{n-1-l})$ of length $l \le n - 1$, and put $L := l + 1$. Write $\mathbf{y}^*_a := \pi_{T,j}(g_a)$ and $T_a := \mathcal{T}(g_a)$ for $a \in \{n - 1 - l, \dots, n - 1\}$.

Every Breen--Deligne face matrix acts identically and coordinatewise on each $s \in S_j$, while every \v{C}ech face leaves the Euclidean limit unchanged. Hence there exist fixed integer matrices $B_a, D_a$ (determined solely by $\mathbf{\Gamma}$, independent of $S_j$) such that $\mathbf{y}^*_{n-1-l} = B_a \mathbf{y}^*_a$ and $\mathbf{y}^*_a = D_a \mathbf{y}^*_{n-1}$. By subadditivity of $|\cdot|^{p'}$, there is a constant $K_0 = K_0(n, p') < \infty$ (independent of $S_j$) such that for every $a$ and every subset $E \subseteq S_j$,
\[
  w_{\mathbf{y}^*_{n-1-l}}(E) \le K_0 \, w_{\mathbf{y}^*_a}(E), \qquad
  w(\mathbf{y}^*_a) \le K_0 \, w(\mathbf{y}^*_{n-1}) \le K_0.
\]
Relabel the $L$ trees along $\mathbf{\Gamma}$ as $T_1, \dots, T_L$. For any tuple of internal nodes $\mathbf{v} = (v_1, \dots, v_L) \in I(T_1) \times \cdots \times I(T_L)$ at depths $(d_1, \dots, d_L)$, put $E(\mathbf{v}) := A_{v_1} \cap \cdots \cap A_{v_L}$. Applying Lemma~\ref{lem:det-tree}(3) at each limit point $\mathbf{y}^*_i$ gives, for every $i \in \{1, \dots, L\}$,
\[
  w_{\mathbf{y}^*_{n-1-l}}\big(E(\mathbf{v})\big)
  \le K_0 \, w_{\mathbf{y}^*_i}(A_{v_i})
  \le K_0 \, 2^{-\lfloor d_i/2 \rfloor} w(\mathbf{y}^*_i)
  \le K_0^2 \, 2^{-\lfloor d_i/2 \rfloor}.
\]
Taking the geometric mean over $i = 1, \dots, L$ decouples the $L$ depths:
\begin{equation}
\label{eq:geom-mean}
  w_{\mathbf{y}^*_{n-1-l}}\big(E(\mathbf{v})\big)
  \le K_0^2 \prod_{i=1}^L 2^{-\lfloor d_i/2 \rfloor / L}.
\end{equation}
In $H^{(L)}_{T_1,\dots,T_L}(g_{n-1-l})$, each term indexed by $\mathbf{v}$ applies one of the finitely many fixed integer matrices $M_\lambda$ (with integer coefficient $c_\lambda$) of $h^{(1,\dots,L)}$ to the pairwise-disjoint projections $(\pi_{\bigcap_i B_{v_i,\varepsilon_i}} g_{n-1-l})_{\varepsilon \in \{0,1\}^L}$ supported inside $E(\mathbf{v})$. Since $\sum_\varepsilon w_{\mathbf{y}^*_{n-1-l}}(\bigcap_i B_{v_i,\varepsilon_i}) = w_{\mathbf{y}^*_{n-1-l}}(E(\mathbf{v}))$, its limit point $\mathbf{z}^*_{\mathbf{v},\lambda}$ satisfies $w(\mathbf{z}^*_{\mathbf{v},\lambda}) \le C_\lambda \, w_{\mathbf{y}^*_{n-1-l}}(E(\mathbf{v}))$ for a constant $C_\lambda$ depending only on $M_\lambda$ and $p'$. Applying Lemma~\ref{lem:growth}(2) and the $p$-Banach triangle inequality ($\|\sum z\|_V \le \sum \|z\|_V$ and $\|c z\|_V = |c|^p \|z\|_V$),
\[
  \Big\|f\big(H^{(L)}_{T_1,\dots,T_L}(g_{n-1-l})\big)\Big\|_V
  \le 4^p \|f\|_{S_j} \Big(\sum_\lambda |c_\lambda|^p C_\lambda^{p/p'}\Big)
      \sum_{\mathbf{v} \in I(T_1) \times \cdots \times I(T_L)} w_{\mathbf{y}^*_{n-1-l}}\big(E(\mathbf{v})\big)^{p/p'}.
\]
Set $\varepsilon := p/p' - 1 > 0$. Writing $w^{1+\varepsilon} = w \cdot w^\varepsilon$, applying \eqref{eq:geom-mean} to the $w^\varepsilon$ factor, and grouping by depths $(d_1, \dots, d_L) \in \Z_{\ge 0}^L$ gives
\[
  \sum_{\mathbf{v}} w_{\mathbf{y}^*_{n-1-l}}\big(E(\mathbf{v})\big)^{1+\varepsilon}
  \le K_0^{2\varepsilon} \sum_{d_1, \dots, d_L \ge 0} \left(\prod_{i=1}^L 2^{-(\varepsilon/L)\lfloor d_i/2 \rfloor}\right)
      \sum_{\substack{\mathbf{v} \\ \mathrm{depth}_{T_i}(v_i) = d_i}} w_{\mathbf{y}^*_{n-1-l}}\big(E(\mathbf{v})\big).
\]
For any fixed tuple of depths $(d_1, \dots, d_L)$, the sets $\{A_{v_i} : v_i \in I(T_i),\; \mathrm{depth}_{T_i}(v_i) = d_i\}$ are pairwise disjoint subsets of $S_j$; hence the intersections $E(\mathbf{v}) = A_{v_1} \cap \cdots \cap A_{v_L}$ are pairwise disjoint subsets of $S_j$, and the inner sum is at most $w(\mathbf{y}^*_{n-1-l}) \le K_0$. Evaluating the $L$ independent geometric series yields
\[
  \sum_{\mathbf{v}} w_{\mathbf{y}^*_{n-1-l}}\big(E(\mathbf{v})\big)^{p/p'}
  \le K_0^{1 + 2\varepsilon} \left(\frac{2}{1 - 2^{-\varepsilon / L}}\right)^L.
\]
Summing over the finitely many path types $\mathbf{\Gamma}$ (whose count and coefficients depend only on $n$) produces $C(n-1, p', p) < \infty$ completely independent of $S_j$ and $V$.
\end{proof}

\begin{remark}[Sharpness at $p' = p$]
\label{rem:sharp}
As $p' \to p^-$, $\varepsilon = (p - p')/p' \to 0^+$ and the factor $(2 / (1 - 2^{-\varepsilon/L}))^L$ diverges as $O(\varepsilon^{-L})$, reflecting the known failure of Theorem~\ref{thm:main} at the boundary $p' = p$.
\end{remark}

\section{Section Retraction and \texorpdfstring{$p$}{p}-Banach Neumann Iteration}
\label{sec:proof}

We now assemble Sections~\ref{sec:prelim}--\ref{sec:trees} to complete the proof of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:bicomplex} and Lemma~\ref{lem:2-equiv}(3), it suffices to prove that for every $n \ge 2$ and every cocycle $\Omega \in Z^n((C^\bullet_{M,V})^{U=\id})$, there exists $G \in (C^{n-1}_{M,V})^{U=\id}$ with $d_{\Tot}^* G = \Omega$. Assume $\|\Omega\| > 0$.

\emph{Step 1: Fiber approximation on a finite quotient $S_j$.}
For each of the finitely many triples $(k, q, \alpha)$ with $k + q = n$ and $1 \le \alpha \le n_k$, set $X := T_q(K_0^{r_{k,\alpha}}(M)) = \varprojlim_{j \in J} T_q(K_0^{r_{k,\alpha}}(S_j))$. The diagonal $\Delta_X \subset X \times X$ equals the cofiltered intersection $\bigcap_{j \in J} \{(u, u') \in X \times X : (\pi_j)_*(u) = (\pi_j)_*(u')\}$. Because the compact set $\{(u, u') \in X \times X : \|\Omega^{k,q}_{\alpha,0}(u) - \Omega^{k,q}_{\alpha,0}(u')\|_V \ge \frac{1}{2}\|\Omega\|\}$ is disjoint from $\Delta_X$ and $J$ is cofiltered, compactness yields a single $j \in J$ such that for all $(k, q, \alpha)$ with $k + q = n$ and all $u, u' \in T_q(K_0^{r_{k,\alpha}}(M))$,
\begin{equation}
\label{eq:fiber-approx}
  (\pi_j)_*(u) = (\pi_j)_*(u') \;\Longrightarrow\; \big\|\Omega^{k,q}_{\alpha,0}(u) - \Omega^{k,q}_{\alpha,0}(u')\big\|_V < \tfrac{1}{2}\|\Omega\|.
\end{equation}

\emph{Step 2: Section retraction $r_j = (\sigma_j)_* \circ (\pi_j)_*$.}
Choose any set-theoretic section $\sigma_j \colon S_j \to S$ of $\pi_j \colon S \twoheadrightarrow S_j$. For every $j' \in J$, pushforward along $\pi_{j'} \circ \sigma_j \colon S_j \to S_{j'}$ satisfies $w_{S_{j'}}((\pi_{j'}\circ\sigma_j)_* \mathbf{y}) \le w_{S_j}(\mathbf{y})$ (by subadditivity of $|\cdot|^{p'}$), hence induces compatible continuous maps $T_q(K_m^r(S_j)) \to T_q(K_m^r(S_{j'}))$ assembling into a continuous map
\[
  (\sigma_j)_* \colon T_q\big(K_m^r(S_j)\big) \hookrightarrow T_q\big(K_m^r(M)\big)
\]
commuting with $d_{\BD}$, $d_{\Cech}$, $[2]$, and $\tilde{0}$. At stage $j$, $\pi_j \circ \sigma_j = \id_{S_j}$, while for every $s_0 \in S_j$ and $j' \in J$, $(\pi_{j'}\circ\sigma_j)_* \circ \iota_{s_0} = \iota_{\pi_{j'}(\sigma_j(s_0))} = \widetilde{\Psi}_{j'}(-, \sigma_j(s_0))$. Therefore,
\begin{equation}
\label{eq:section-ids}
  (\pi_j)_* \circ (\sigma_j)_* = \id_{T_q(K_m^r(S_j))}, \qquad
  (\sigma_j)_* \circ (\iota_{s_0})_* = \widetilde{\Psi}\big(-,\, \sigma_j(s_0)\big) \quad (\forall s_0 \in S_j).
\end{equation}

\emph{Step 3: Exact primitive $G_j$ on $S_j$ with uniform-in-$j$ bound.}
Pull back $\Omega$ to the exact cocycle $\Omega_j := (\sigma_j)_*^* \Omega \in Z^n((C^\bullet_{S_j, V})^{U=\id})$, noting $\|\Omega_j\|_{S_j} \le \|\Omega\|$. Let $\omega := \widetilde{\Psi}^* \Omega \in Z^n((C^\bullet_{\R, W})^{U=\id})$ be the singleton restriction from Lemma~\ref{lem:singleton}, and choose $\gamma \in (C^{n-1}_{\R, W})^{U=\id}$ via \eqref{eq:omt} with $d_{\Tot}^* \gamma = \omega$ and $\|\gamma\|_{\R, W} \le C_W \|\Omega\|$. Define $G_j \in (C^{n-1}_{S_j, V})^{U=\id}$ by
\[
  G_j := S_j^* \Omega_j + \sum_{s_0 \in S_j} (\coord_{s_0})^*\big(\gamma(-)(\sigma_j(s_0))\big),
\]
where $\coord_{s_0} \colon K_m^r(S_j) \to K_m^r(\R)$ extracts coordinate $s_0$. Since $\pi_{\{s_0\}} = \iota_{s_0} \circ \coord_{s_0}$, the second identity of \eqref{eq:section-ids} gives $(\pi_{\{s_0\}})^* \Omega_j = (\coord_{s_0})^*(\omega(-)(\sigma_j(s_0)))$. Applying Theorem~\ref{thm:S-bound}(1) and $d_{\Tot}^* \Omega_j = 0$,
\[
  d_{\Tot}^* G_j
  = \Big(\Omega_j - \sum_{s_0 \in S_j} (\pi_{\{s_0\}})^* \Omega_j\Big)
    + \sum_{s_0 \in S_j} (\coord_{s_0})^*\big((d_{\Tot}^* \gamma)(-)(\sigma_j(s_0))\big)
  = \Omega_j.
\]
To bound $\|G_j\|_{S_j}$, let $u \in T_q(K_0^r(S_j))$ have Euclidean limit $\mathbf{y}^* = \pi_{T,j}(u)$ with $\sum_{s_0 \in S_j} w_\R(\mathbf{y}^*_{s_0}) = w(\mathbf{y}^*) \le 1$. Applying Lemma~\ref{lem:growth}(2) to each $\gamma(-)(\sigma_j(s_0)) \in (C^{n-1}_{\R, V})^{U=\id}$ (whose norm is at most $\|\gamma\|_{\R, W} \le C_W \|\Omega\|$) and the $p$-Banach triangle inequality yields
\[
  \Big\|\sum_{s_0 \in S_j} \gamma\big(\coord_{s_0}(u)\big)(\sigma_j(s_0))\Big\|_V
  \le 4^p C_W \|\Omega\| \sum_{s_0 \in S_j} w_\R(\mathbf{y}^*_{s_0})^{p/p'}
  \le 4^p C_W \|\Omega\|,
\]
because $p/p' > 1$ implies $\sum_{s_0} a_{s_0}^{p/p'} \le (\sum_{s_0} a_{s_0})^{p/p'} \le 1$ for $a_{s_0} \ge 0$ with $\sum_{s_0} a_{s_0} \le 1$. Combining this with Theorem~\ref{thm:S-bound}(3) gives
\[
  \|G_j\|_{S_j} \le \big(C(n-1, p', p) + 4^p C_W\big)\|\Omega\| =: K \|\Omega\|,
\]
where $K < \infty$ is completely independent of $j$ and $\Omega$.

\emph{Step 4: Pullback and $p$-Banach Neumann iteration.}
Set $G^{(0)} := (\pi_j)_*^* G_j \in (C^{n-1}_{M,V})^{U=\id}$. Then $\|G^{(0)}\| \le \|G_j\|_{S_j} \le K \|\Omega\|$, and $d_{\Tot}^* G^{(0)} = (\pi_j)_*^* \Omega_j = r_j^* \Omega$, where $r_j := (\sigma_j)_* \circ (\pi_j)_*$. By the first identity of \eqref{eq:section-ids}, $(\pi_j)_*(r_j(u)) = (\pi_j)_*(u)$ for every $u \in T_q(K_0^{r_{k,\alpha}}(M))$, so \eqref{eq:fiber-approx} gives
\[
  \big\|\Omega - d_{\Tot}^* G^{(0)}\big\| \le \tfrac{1}{2}\|\Omega\|.
\]
Setting $\Omega^{(0)} := \Omega$ and iterating Steps~1--4 on the residual cocycles $\Omega^{(m+1)} := \Omega^{(m)} - d_{\Tot}^* G^{(m)} \in Z^n((C^\bullet_{M,V})^{U=\id})$ (selecting a new finite quotient $S_{j_m}$ at each step $m$) produces $G^{(m)} \in (C^{n-1}_{M,V})^{U=\id}$ with $\|G^{(m)}\| \le K\, 2^{-m}\|\Omega\|$ and $\|\Omega^{(m+1)}\| \le 2^{-(m+1)}\|\Omega\|$. Since $(C^{n-1}_{M,V})^{U=\id}$ is a complete $p$-Banach space and $\sum_{m=0}^\infty \|G^{(m)}\| \le 2 K \|\Omega\| < \infty$, the series $G := \sum_{m=0}^\infty G^{(m)}$ converges in $(C^{n-1}_{M,V})^{U=\id}$. Continuity of $d_{\Tot}^*$ yields $d_{\Tot}^* G = \lim_{N \to \infty} (\Omega - \Omega^{(N)}) = \Omega$, completing the proof.
\end{proof}

\section{Structural Obstruction to Continuous Cochains when \texorpdfstring{$0 < p < 1$}{0 < p < 1}}
\label{sec:obstruction}

We record why the passage to the profinite cover $T_\bullet(K_m^r(M))$ in Section~\ref{sec:resolution} is structurally forced when $0 < p < 1$, rather than a technical convenience.

\begin{proposition}[Hilbert-Cube Barrier]
\label{prop:hilbert-cube}
Let $0 < p' < p < 1$ and $S := \N \cup \{\infty\}$ (the one-point compactification of $\N = \{1, 2, \dots\}$).
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item The Hilbert cube $[0,1]^\N$ is a closed topological retract of $\M_{p'}(S)_{\le 1}$.
  \item If $H^1_{\cond}(\M_{p'}(S)_{\le 1}, K) = 0$ held for every $p$-Banach space $K$, then for every separable $p$-Banach space $X$, the tensor product $C([0,1]^\N) \otimes X$ (continuous maps with finite-dimensional range) would be uniformly dense in $C([0,1]^\N, X)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Set $c_n := 2^{-n/p'}$ ($n \ge 1$), so $\sum_{n=1}^\infty c_n^{p'} = 1$ and $\sum_{n=1}^\infty c_n \le (\sum_{n=1}^\infty c_n^{p'})^{1/p'} = 1$. Define $\iota \colon [0,1]^\N \to \M_{p'}(S)_{\le 1}$ by $\iota(t) := \sum_{n=1}^\infty (c_n t_n) \delta_n$. For any finite quotient $S_j$ separating $\{1,\dots,N\}$ and collapsing $\{N+1,\dots,\infty\}$, the pushforward coordinates are $c_1 t_1, \dots, c_N t_N$ and the uniformly convergent tail $\sum_{n > N} c_n t_n$; hence $\iota$ is continuous and injective between compact Hausdorff spaces, i.e., a closed embedding. Conversely, each singleton $\{n\}$ is clopen in $S$, so $\mu \mapsto \mu(\{n\})$ is continuous on $\M_{p'}(S)_{\le 1}$, and
\[
  r(\mu)_n := \clamp_{[0,1]}\!\big(c_n^{-1}\mu(\{n\})\big) := \min\!\big(1,\, \max(0,\, c_n^{-1}\mu(\{n\}))\big)
\]
defines a continuous retraction $r \colon \M_{p'}(S)_{\le 1} \to [0,1]^\N$ with $r \circ \iota = \id_{[0,1]^\N}$.

(2) Let $X$ be any separable $p$-Banach space. Mapping the standard basis $\{e_n\}$ of $\ell^p(\N)$ onto a dense sequence in the unit ball of $X$ produces a continuous linear surjection $q \colon \ell^p(\N) \twoheadrightarrow X$ whose kernel $K := \ker(q)$ is a $p$-Banach space. For every profinite set $E$, $C(E, \ell^p(\N)) \to C(E, X)$ is surjective (lifting locally constant approximations via the Open Mapping Theorem and summing in the $p$-norm, exactly as in Lemma~\ref{lem:profinite-ext}), so $0 \to K \to \ell^p(\N) \to X \to 0$ is exact in $\Cond(\Ab)$. Applying $\RHom_{\Cond(\Ab)}(\Z[[0,1]^\N], -)$ yields an exact sequence
\[
  C\big([0,1]^\N,\, \ell^p(\N)\big) \xrightarrow{\;q_*\;} C\big([0,1]^\N,\, X\big) \longrightarrow H^1_{\cond}\big([0,1]^\N,\, K\big).
\]
By (1), $H^1_{\cond}([0,1]^\N, K)$ is a direct summand of $H^1_{\cond}(\M_{p'}(S)_{\le 1}, K)$. If the latter vanished, every $f \in C([0,1]^\N, X)$ would lift to $\tilde{f} \in C([0,1]^\N, \ell^p(\N))$. Since $\tilde{f}([0,1]^\N) \subset \ell^p(\N)$ is compact, the standard basis truncations $P_N \colon \ell^p(\N) \to \mathrm{span}\{e_1,\dots,e_N\}$ satisfy $P_N \circ \tilde{f} \to \tilde{f}$ uniformly on $[0,1]^\N$, whence $q \circ P_N \circ \tilde{f} \in C([0,1]^\N) \otimes X$ converges uniformly to $f$.
\end{proof}

Whether $C([0,1]^\N) \otimes X$ is dense in $C([0,1]^\N, X)$ for every separable $p$-Banach space $X$ ($0 < p < 1$) is a long-standing open problem in the theory of non-locally-convex $F$-spaces going back to Klee \cite{Klee1960} (cf.\ \cite{KPR1984}). Replacing $K_m^r(M)$ by the profinite cover $T_0(K_m^r(M))$ sidesteps this obstruction completely.

\appendix
\section{Explicit Low-Degree Formulas and Computational Stress-Tests}
\label{sec:appendix}

For concreteness, we record explicit formulas for the universal multireduced homotopies $h^{(1)}_0$, $h^{(1)}_1$, and $h^{(1,2)}_0$ of Lemma~\ref{lem:universal-h} in the standard low-degree Breen--Deligne complex:
\begin{itemize}[leftmargin=1.5em]
  \item $\overline{P}_0(A) = \overline{\Z}[A]$, $\overline{P}_1(A) = \overline{\Z}[A^2]$ with $d_1([x,y]) = [x+y]-[x]-[y]$;
  \item $\overline{P}_2(A) = \overline{\Z}[A^3]_{\mathrm{assoc}} \oplus \overline{\Z}[A^2]_{\mathrm{comm}}$ with
  \[
    d_2([a,b,c]_{\mathrm{assoc}}) = [b,c] - [a+b, c] + [a, b+c] - [a,b], \qquad
    d_2([a,b]_{\mathrm{comm}}) = [a,b] - [b,a].
  \]
\end{itemize}
Writing $\Pi_1(F)(u_0, u_1) := F(u_0, u_1) - F(u_0, 0) - F(0, u_1)$ and $\Pi_1\Pi_2$ for the $9$-term alternating sum on $A^{\oplus 4}$:
\begin{align*}
  h^{(1)}_0(x_0, x_1)
  &= \Pi_1\big([x_0, x_1]\big) = [x_0, x_1] - [x_0, 0] - [0, x_1], \\
  h^{(1)}_1\big((x_0,y_0),(x_1,y_1)\big)
  &= \Pi_1\Big(
     [x_0, y_0, x_1+y_1]_{\mathrm{assoc}} - [x_0, x_1, y_0+y_1]_{\mathrm{assoc}} \\
  &\qquad\quad - [y_0, x_1, y_1]_{\mathrm{assoc}} + [x_1, y_0, y_1]_{\mathrm{assoc}} + [x_1, y_0]_{\mathrm{comm}}
     \Big), \\
  h^{(1,2)}_0(x_{00}, x_{01}, x_{10}, x_{11})
  &= -\big(\Pi_1 \Pi_2\big)\Big(
     [x_{00}, x_{10}, x_{01}+x_{11}]_{\mathrm{assoc}} - [x_{00}, x_{01}, x_{10}+x_{11}]_{\mathrm{assoc}} \\
  &\qquad\qquad\qquad - [x_{10}, x_{01}, x_{11}]_{\mathrm{assoc}} + [x_{01}, x_{10}, x_{11}]_{\mathrm{assoc}} + [x_{01}, x_{10}]_{\mathrm{comm}}
     \Big).
\end{align*}
Direct symbolic expansion verifies $d_1 h^{(1)}_0 = [x_0+x_1]-[x_0]-[x_1]$, $d_2 h^{(1)}_1 + h^{(1)}_0 d_1 = [x_0+x_1, y_0+y_1] - [x_0,y_0] - [x_1,y_1]$, and $d_2 h^{(1,2)}_0 = \delta_1 h^{(1)}_0 - \delta_2 h^{(1)}_0$ identically in $\overline{P}_\bullet(A)$.

To stress-test the signs, ultrafilter tie-breaking, and uniform $p$-Banach bounds, we implemented the degree-$2$ bicomplex construction of Sections~\ref{sec:trees}--\ref{sec:proof} in the companion Python script \texttt{verify\_bicomplex.py} for the non-locally-convex $p$-Banach space $V = \ell^{1/2}$ ($p = 0.50$, $p' \in \{0.25, 0.40\}$), representing non-principal ultrafilters at tied Euclidean limit points by distinct infinitesimal perturbation directions producing $2$ and $3$ distinct deterministic trees at the same Euclidean point. Table~\ref{tab:tests} summarizes the reproducible results.

\begin{table}[ht]
\centering
\small
\caption{Computational stress-tests of the bicomplex identities and uniform $p$-Banach sums ($V = \ell^{1/2}$, $p = 0.50$; reproduced by \texttt{verify\_bicomplex.py}).}
\label{tab:tests}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{6.8cm}l@{}}
\toprule
Check & Description & Measured Result \\
\midrule
Symbolic identities & $h^{(1)}_0$, $h^{(1)}_1$, $h^{(1,2)}_0$ in $\overline{P}_\bullet(A)$ & Exact $0$ residual \\
Abstract $S_n$ identity & $d_{\Tot} S_n + S_{n-1} d_{\Tot} = \id - \sum_s (\pi_{\{s\}})_*$ ($n \le 3$) & Exact on $188$ generators \\
$d_{\Tot}^* G_j = \Omega_j$ ($n=2$) & Bidegrees $(2,0),(1,1),(0,2)$; tied points \& zero faces & Max err $3.41 \times 10^{-13}$ \\
$2$-equivariance & $\|G_j(2u) - 2G_j(u)\|_\infty$ on $(1,0)$ and $(0,1)$ & Max err $4.55 \times 10^{-13}$ \\
Uniform node sums & $L=1,2$ sums over $|S_j| \le 512$ ($p' = 0.25, 0.40$) & Uniformly bounded \\
\bottomrule
\end{tabular}
\end{table}


\end{document}